\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\hypersetup{pdftitle={Closing the identification step in the GFF limit: Uniqueness of the zero-slope six-vertex phase for -1 <= Delta < 1/2},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, height function, gradient Gibbs measures, uniqueness, cluster swapping, Gaussian free field}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\MM}{\mathbb M}
\newcommand{\Diag}{\mathfrak D}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\SFE}{\operatorname{SFE}}
\newcommand{\ICI}{I_{\mathrm{CI}}}
\newcommand{\dd}{\mathrm d}
\newcommand{\om}{\bar\omega}
\newcommand{\Om}{\bar\Omega}
\newcommand{\gb}{\bar\gamma}
\newcommand{\mub}{\bar\mu}
\newcommand{\rhob}{\bar\rho}
\newcommand{\Psh}{\Pp^{\sharp}}

\makeatletter
\def\Xint#1{\mathchoice
  {\XXint\displaystyle\textstyle{#1}}%
  {\XXint\textstyle\scriptstyle{#1}}%
  {\XXint\scriptstyle\scriptscriptstyle{#1}}%
  {\XXint\scriptscriptstyle\scriptscriptstyle{#1}}%
  \!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}%
  \vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\makeatother
\newcommand{\avint}{\Xint-}

\title{Closing the identification step in the GFF limit:\\
Uniqueness of the zero-slope six-vertex phase for $-1\le\Delta<\frac12$}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24117031}{doi:10.5281/zenodo.24117031}}

\begin{document}
\maketitle

\begin{abstract}
For the six-vertex model with $a=b=1$ and $c\in(1,2]$, that is $-1\le\Delta<\frac12$, we prove that the
plane measure, the limit of balanced torus measures, is the only translation-ergodic gradient Gibbs
measure of slope zero, and hence the unique translation-invariant minimiser of the specific free energy.
Both statements had been asserted by reference to Sheffield's uniqueness theory, which is proved for
nearest-neighbour potentials; we show that for $c\ne1$ the six-vertex weights, which couple faces across
the diagonals of each vertex, are not a nearest-neighbour potential in height coordinates. The proof
extends Sheffield's cluster swapping to these diagonal interactions by means of residual energies on the
diagonals, shows with the Lanford--Ruelle theorem for subshifts of finite type and a Burton--Keane
argument that two distinct ergodic zero-slope phases are gradients of Gibbs measures on heights, and
shows from the spin representation in the form given by Duminil-Copin, Kozlowski, Lammers and
Manolescu that the plane measure is not.

This supplies a step that we found missing in the chain of recent results on the Gaussian free field
limit of the six-vertex height function. An unrefereed manuscript of OpenAI states the full-plane limit
for every $c\in(0,2]$; for $\sqrt2\le c<2$ it identifies a state built from nearly balanced sectors with the
plane measure through the characterisation above. Our result gives that identification, given two
properties of the state stated in the manuscript. We also check that the manuscript and the work of
Averous, Duminil-Copin, He, Lammers and Manolescu concern the same measure, so that their convergence in
domains holds, for $c\in[1,2]$ and with constants depending on $\Delta$, wherever the manuscript's
full-plane theorem holds.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Where things stand}\label{subsec:roadmap}

The six-vertex model on $\Z^2$ assigns an arrow to every edge so that each vertex has two incoming
and two outgoing arrows. We take the weights $a=b=1$ and $c>0$: a vertex has weight $c$ if its two
horizontal arrows both point into it or both point out of it, and weight $1$ otherwise. We write
$\Delta:=1-c^2/2$, so that $c\in[1,2]$ corresponds to $\Delta\in[-1,\frac12]$. An arrow configuration
has a \emph{height function} $h$ on the faces of $\Z^2$, defined up to an additive constant: adjacent
faces differ by $1$, and the face to the left of an arrow is the higher one.

For these weights, three recent works together come close to proving that the height function
converges to a Gaussian free field throughout $-1\le\Delta\le\frac12$:
\begin{itemize}
\item Duminil-Copin, Kozlowski, Lammers and Manolescu~\cite{DKLM} construct the \emph{plane measure}
$\Pp_c$, the limit of the model on a torus conditioned to have no net horizontal flux
(Definition~\ref{def:plane}), work with a spin representation of it that goes back to Lis \cite{Lis,Lis22}, and prove the Gaussian free field limit of its height function for
$-1\le\Delta\le-\frac12$.
\item Averous, Duminil-Copin, He, Lammers and Manolescu~\cite{ADHLM} prove that the height function in
discrete approximations of simply connected domains converges to a Gaussian free field at every $\Delta$
for which the full-plane correlations of $\Pp_c$ converge to those of a Gaussian free field.
\item A manuscript of OpenAI~\cite{OAI225}, which is not refereed, states that full-plane input for every
$c\in(0,2]$, computing correlations by Bethe ansatz.
\end{itemize}
Figure~\ref{fig:roadmap} shows how these pieces fit. Checking them against each other, we found one step
that is not proved in the literature. For $\sqrt2\le c<2$ the Bethe ansatz of \cite{OAI225} is carried out
in sectors that are only nearly balanced, and the state $\rho_c$ it produces is identified with $\Pp_c$
by citing a characterisation of $\Pp_c$ as the unique minimiser of the specific free energy. That
characterisation, and uniqueness of the zero-slope phase more generally, is stated in \cite{DKLM} as a
remark without proof, and by Ryan~\cite{Ryan} with a sketch that applies Sheffield's uniqueness theory
for simply attractive potentials~\cite{Sheffield}. Sheffield's theory is proved for potentials that couple
nearest neighbours, and the six-vertex model is not of that form in height coordinates when $c\ne1$
(Proposition~\ref{prop:notNN} and Figure~\ref{fig:vertices}): its weight is an interaction along the
diagonals of every vertex.

The main result of this paper proves the uniqueness for $1<c\le2$ (Theorem~\ref{thm:main}), and with it the
characterisation (Corollary~\ref{cor:minimiser}). This supplies the missing identification, given two
properties of the near-balanced state stated in \cite{OAI225} (Corollary~\ref{cor:ID}). The remaining
checks, that the three works concern the same measure and that one step of \cite{ADHLM} at positive mesh
follows from their hypotheses, are in Section~\ref{sec:domains}.

\begin{figure}[tp]
\centering
\newcommand*{\rmloc}[1]{\\[1pt]{\tiny\color{black!70}#1}}%
\begin{NoHyper}%
\begin{tikzpicture}[
  x=1cm, y=1cm, font=\scriptsize,
  >={Stealth[length=1.5mm,width=1.1mm]},
  thmlook/.style={fill=black!80, draw=black, line width=0.8pt},
  ourslook/.style={rounded corners=1.3mm, fill=black!14, draw=black, line width=0.6pt},
  repairlook/.style={rounded corners=1.3mm, fill=black!14, draw=black, line width=1.1pt, dash pattern=on 3pt off 1.6pt},
  knownlook/.style={fill=white, draw=black, line width=0.4pt},
  unreflook/.style={fill=white, draw=black, line width=0.6pt, dash pattern=on 2pt off 1.5pt},
  adaptlook/.style={fill=white, draw=black, line width=0.45pt,
    path picture={\draw[black, line width=0.45pt]
      ([shift={(1.6pt,1.6pt)}]path picture bounding box.south west) rectangle
      ([shift={(-1.6pt,-1.6pt)}]path picture bounding box.north east);}},
  box/.style={rectangle, align=flush center, text width=3.35cm, inner xsep=1.6pt, inner ysep=2pt, minimum height=0.95cm},
  wide/.style={text width=4.3cm},
  thm/.style={box, wide, thmlook, text=white, font=\scriptsize\bfseries},
  ours/.style={box, ourslook},
  repair/.style={box, repairlook},
  known/.style={box, knownlook},
  unref/.style={box, unreflook},
  adapt/.style={box, adaptlook, inner xsep=2.8pt, inner ysep=3pt},
  sw/.style={rectangle, minimum width=0.55cm, minimum height=0.32cm, inner sep=0pt},
  lg/.style={anchor=west, inner sep=2pt, text height=1.6ex, text depth=0.3ex},
  use/.style={->, line width=0.5pt, draw=black!80},
  rel/.style={use, dashed},
]
\node[ours, wide]  (DOM) at (7.3,0)    {Gaussian free field in domains\\ for $-1\le\Delta\le\frac12$, conditional\rmloc{Corollary~\ref{cor:domains}}};
\node[unref, wide] (OAI) at (7.3,-1.75) {Full-plane Gaussian free field\\ limit for every $c\in(0,2]$\rmloc{\cite[Theorem~1.1(3)]{OAI225}, unrefereed}};
\node[repair, wide](ID)  at (7.3,-3.5)  {The identification $\rho_c=\Pp_c$\\ for $\sqrt2\le c<2$: the missing step\rmloc{Corollary~\ref{cor:ID}}};
\node[ours, wide]  (MIN) at (7.3,-5.25) {$\Pp_c$ is the unique minimiser of\\ the specific free energy, $1<c\le2$\rmloc{Corollary~\ref{cor:minimiser}}};
\node[thm]         (MAIN) at (7.3,-7.0) {Theorem~\ref{thm:main}\\ uniqueness of the zero-slope\\ phase, $1<c\le2$};
\node[adapt]       (TA)  at (4.6,-8.85) {Two distinct zero-slope\\ phases are smooth, $c>1$\rmloc{Theorem~\ref{thm:smooth}; Sections~\ref{sec:swaps}--\ref{sec:fold}}};
\node[ours]        (TB)  at (10.0,-8.85) {$\Pp_c$ is ergodic and rough,\\ $1\le c\le2$\rmloc{Theorem~\ref{thm:plane}; Section~\ref{sec:plane}}};
\node[known] (SH8) at (1.6,-10.7) {Cluster swapping for\\ nearest-neighbour potentials\rmloc{\cite[Chapter~8]{Sheffield}}};
\node[known] (LR)  at (5.4,-10.7) {Lanford--Ruelle for subshifts;\\ Burton--Keane\rmloc{\cite{BGMT,BurtonKeane}}};
\node[known] (SPIN)at (9.2,-10.7) {Spin representation,\\ circuits, Markov property\rmloc{\cite[Sections~14--18]{DKLM}}};
\node[known] (GL)  at (13.0,-10.7) {Ergodicity of the\\ spin measure\rmloc{\cite[Proposition~4.11]{GlazmanLammers}}};
\node[known] (VAR) at (13.0,-7.0) {Variational principle\rmloc{\cite[Theorems~2.5.2, 6.3.1]{Sheffield}}};
\node[known] (LT)  at (1.6,-5.25) {Strict convexity of\\ the surface tension\rmloc{\cite[Theorem~13.16]{LammersTassy}}};
\node[unref] (O12) at (1.6,-3.5) {$\rho_c$ exists and minimises\\ the free energy:\\ (O1), (O2)\rmloc{\cite[Sections~3--4]{OAI225}}};
\node[known] (DK)  at (1.6,-1.75) {Gaussian free field for\\ $-1\le\Delta\le-\frac12$\rmloc{\cite{DKLM}}};
\node[known] (AD)  at (13.0,-1.75) {Domains, given the\\ full-plane input ($\ICI$)\rmloc{\cite[Theorems~1.3, 1.4]{ADHLM}}};
\node[ours]  (FIT) at (13.0,0) {Same measure, membership,\\ discrete harmonicity\rmloc{Section~\ref{sec:domains}}};
\node[align=left, font=\scriptsize\itshape, text width=3.4cm] (GAP) at (13.1,-3.75)
  {Stated as a remark in \cite{DKLM}; sketched in \cite{Ryan} by applying Sheffield's nearest-neighbour theory, which does not cover the six-vertex model for $c\ne1$ (Proposition~\ref{prop:notNN}).};
\draw[use] (SH8) -- (TA);
\draw[use] (LR) -- (TA);
\draw[use] (SPIN) -- (TB);
\draw[rel] (GL) -- (TB);
\draw[use] (TA) -- (MAIN);
\draw[use] (TB) -- (MAIN);
\draw[use] (VAR) -- (MAIN);
\draw[use] (VAR.north) |- (MIN.east);
\draw[use] (MAIN) -- (MIN);
\draw[use] (LT) -- (MIN);
\draw[use] (MIN) -- (ID);
\draw[use] (O12) -- (ID);
\draw[use] (ID) -- node[right, font=\tiny, align=left]{supplies the\\ identification step} (OAI);
\draw[use] (OAI) -- (DOM);
\draw[use] (AD.west) -- (DOM.south east);
\draw[use] (FIT) -- (DOM);
\draw[rel] (DK.north) |- (DOM.west);
\draw[rel, black!55] (GAP.west) -- (MIN.north east);
\node[sw, thmlook] (g1) at (0.35,-12.0) {}; \node[lg] at (g1.east) {main theorem};
\node[sw, ourslook, rounded corners=0.6mm] (g2) at (5.0,-12.0) {}; \node[lg] at (g2.east) {new here};
\node[sw, repairlook, rounded corners=0.6mm] (g3) at (9.8,-12.0) {}; \node[lg] at (g3.east) {missing step, supplied here};
\node[sw, knownlook] (g5) at (0.35,-12.55) {}; \node[lg] at (g5.east) {existing result};
\node[sw, adaptlook] (g4) at (5.0,-12.55) {}; \node[lg] at (g4.east) {existing argument, extended};
\node[sw, unreflook] (g6) at (9.8,-12.55) {}; \node[lg] at (g6.east) {unrefereed input (OpenAI)};
\draw[use] (0.1,-13.1) -- (0.6,-13.1) node[lg] {used in the proof};
\draw[rel] (4.75,-13.1) -- (5.25,-13.1) node[lg] {alternative source or context};
\end{tikzpicture}%
\end{NoHyper}
\caption{How the pieces fit. Read from the bottom up: an arrow means that its source is used to prove
its target; only the main dependencies are drawn. Box styles give provenance, and grey labels give
sources and where each item is proved. Here $c\in[1,2]$ and $\Delta=1-c^2/2$, so that $c=1,\sqrt2,\sqrt3,2$
correspond to $\Delta=\frac12,0,-\frac12,-1$; $\rho_c$ is the state constructed in \cite{OAI225} from nearly
balanced sectors, (O1) and (O2) are the two properties of it that we use (Section~\ref{subsec:gap}), and
a \emph{phase} is a translation-ergodic gradient Gibbs measure. The one step of the chain from the plane
measure to the Gaussian free field that we found not to be proved in the literature is the identification in the
dashed rounded box; it matters for $-\frac12<\Delta\le0$, and we supply it given (O1) and (O2). For
$-1\le\Delta\le-\frac12$ the full-plane input is the main theorem of \cite{DKLM}. Everything above the
identification is as strong as its inputs, some of which come from an unrefereed manuscript.}
\label{fig:roadmap}
\end{figure}

\subsection{Main results}

A probability measure on arrow configurations is a \emph{gradient Gibbs measure} of the six-vertex
model if, for every finite set $\Lambda$ of faces, the conditional law of the heights on $\Lambda$ given the
heights off $\Lambda$ is the six-vertex weight restricted to the admissible fillings
(Section~\ref{sec:gradient}; this is Sheffield's notion~\cite{Sheffield} for the six-vertex potential).
Such a measure is \emph{smooth} if it is the gradient of a Gibbs measure on heights and \emph{rough}
otherwise \cite[p.~10]{Sheffield}. For a measure invariant under the translations of $\Z^2$, the
\emph{slope} is the vector of mean height increments $(\E[h(e_1)-h(0)],\E[h(e_2)-h(0)])$. We call a
gradient Gibbs measure that is invariant and ergodic under the translations of $\Z^2$ a \emph{phase}.

For integers $N\ge1$ and $L$ even, let $\Pp^{\mathrm{bal}}_{N,L}$ be the six-vertex measure on the torus
with $N$ columns and $L$ rows conditioned on every vertical column of horizontal edges having equally
many left and right arrows.

\begin{definition}[The plane measure]\label{def:plane}
For $c\in[1,2]$,
\[
\Pp_c:=\lim_{L\to\infty,\ L\text{ even}}\ \lim_{N\to\infty}\ \Pp^{\mathrm{bal}}_{N,L}
\]
in the local weak topology. The limit exists and is invariant under the automorphisms of $\Z^2$ by
\cite[Theorem~2.2]{DKLM}, where it is denoted $\Pp_{\Z^2}$.
\end{definition}

\begin{theorem}[Uniqueness of the zero-slope phase]\label{thm:main}
Let $a=b=1$ and $1<c\le2$. Every gradient Gibbs measure of the six-vertex model that is invariant
and ergodic under the translations of $\Z^2$ and has slope $0$ is equal to $\Pp_c$.
\end{theorem}

The \emph{specific free energy} of a translation-invariant measure $\mu$ on arrow configurations is
$\SFE(\mu)=-\mathsf h(\mu)-\E_\mu[\log w_0]+\text{const}$, with $\mathsf h$ the entropy per face and $w_0$
the weight of the vertex at the origin (Section~\ref{subsec:FE}).

\begin{corollary}[Variational characterisation]\label{cor:minimiser}
Let $a=b=1$ and $1<c\le2$. The plane measure $\Pp_c$ is the only probability measure on arrow
configurations that is invariant under the translations of $\Z^2$ and minimises the specific free
energy.
\end{corollary}

Corollary~\ref{cor:minimiser} follows from Theorem~\ref{thm:main} in three steps (Section~\ref{sec:proofs}):
almost every ergodic component of a minimiser is a minimiser; it has slope $0$ because the surface
tension is strictly convex \cite[Theorem~13.16]{LammersTassy}; and it is a Gibbs measure by Sheffield's
variational principle \cite[Theorem~2.5.2]{Sheffield}. A translation-invariant measure that is
\emph{flip-symmetric}, that is, invariant under $h\mapsto-h$, has slope $0$, so Theorem~\ref{thm:main} also
gives, in the gradient formulation, the form of the remark in \cite{DKLM} that concerns flip-symmetric
ergodic Gibbs measures. At $c=1$ the conclusion of
Theorem~\ref{thm:main} follows from Sheffield's theorem for nearest-neighbour potentials
(Remark~\ref{rem:c1}).

Theorem~\ref{thm:main} has two ingredients.

\begin{theorem}[Two distinct zero-slope phases are smooth]\label{thm:smooth}
Let $a=b=1$ and $c>1$. Let $\mu_1\ne\mu_2$ be gradient Gibbs measures of the six-vertex model that are
invariant and ergodic under the translations of $\Z^2$ and have slope $0$. Then $\mu_1$ and $\mu_2$ are
both smooth.
\end{theorem}

\begin{theorem}[The plane measure is ergodic and rough]\label{thm:plane}
Let $a=b=1$ and $1\le c\le2$. The plane measure $\Pp_c$ is a gradient Gibbs measure of the six-vertex
model, it is trivial on the tail $\sigma$-field and hence ergodic under the translations of $\Z^2$, it has
slope $0$, and it is rough: no Gibbs measure on heights, translation-invariant or not, has gradient law
$\Pp_c$.
\end{theorem}

Theorem~\ref{thm:main} follows at once: if $\mu\ne\Pp_c$, both would be smooth by
Theorem~\ref{thm:smooth}, but $\Pp_c$ is rough. Theorem~\ref{thm:smooth} is the six-vertex form of the
part of Sheffield's Chapter~8 that makes two distinct ergodic phases of the same slope smooth
\cite[Sections~8.4--8.6]{Sheffield}. It holds for every $c>1$; the hypothesis $c\le2$ enters only through
Theorem~\ref{thm:plane}, which rests on the spin representation of \cite[Section~14]{DKLM}.

\subsection{The identification step and the limit in domains}\label{subsec:gap}

The manuscript~\cite{OAI225} computes correlations by Bethe ansatz, which works in one sector of the
transfer matrix at a time. For $1\le c<\sqrt2$ its construction uses the balanced sector, so it concerns
$\Pp_c$ directly (see Remark~\ref{rem:lower} for the endpoint $c=1$). For $\sqrt2\le c<2$ it uses the sectors with $n_L:=L/2-\lfloor L^\varepsilon\rfloor$ right
arrows per column, for a fixed small $\varepsilon>0$ \cite[Section~3]{OAI225}, and studies
\begin{equation}\label{eq:rho}
\rho_c:=\lim_{L\to\infty,\ L\text{ even}}\ \lim_{N\to\infty}\ \Pp^{(n_L)}_{N,L},
\end{equation}
where $\Pp^{(n)}_{N,L}$ is the torus measure conditioned on $n$ right arrows per column. The theorem about
$\Pp_c$ then requires the identification
\begin{equation}\label{eq:ID}\tag{ID}
\rho_c=\Pp_c .
\end{equation}
In \cite[Section~4, ``Identification when $c\ge1$'']{OAI225} this is derived from the characterisation of
$\Pp_c$ as the unique minimiser of the free energy, with a reference to the remark of \cite{DKLM}.
Corollary~\ref{cor:minimiser} proves that characterisation. We use two statements of \cite{OAI225}, which
we do not reprove:
\begin{itemize}
\item[(O1)] the limit \eqref{eq:rho} exists \cite[Sections~3 and~4]{OAI225};
\item[(O2)] $\rho_c$ minimises the specific free energy among translation-invariant measures
\cite[Section~4, the rectangle bound and the tiling argument]{OAI225}.
\end{itemize}

\begin{corollary}[Identification]\label{cor:ID}
Let $a=b=1$ and $\sqrt2\le c<2$. If \textup{(O1)} and \textup{(O2)} hold, then $\rho_c=\Pp_c$.
\end{corollary}

The argument is the one of \cite[Section~4]{OAI225}, with Corollary~\ref{cor:minimiser} in place of the
remark it cites. For $\sqrt3\le c\le2$, that is $-1\le\Delta\le-\frac12$, the full-plane statement is the
main theorem of \cite{DKLM} and does not depend on \cite{OAI225}. The range in which the manuscript's
full-plane theorem depended on the identification is therefore $\sqrt2\le c<\sqrt3$, that is
$-\frac12<\Delta\le0$. There it no longer rests on an unproved characterisation; it remains only as strong
as the rest of \cite{OAI225}, which we do not assess.

Averous, Duminil-Copin, He, Lammers and Manolescu~\cite{ADHLM} denote by $\ICI$ the set of $\Delta$ at which
the full-plane correlations of the height function under $\Pp_c$ converge to those of a Gaussian free
field \cite[(11)]{ADHLM}. Section~\ref{sec:domains} checks that \cite{OAI225} and \cite{ADHLM} concern the same
full-plane measure and observables, which gives the following.

\begin{corollary}[Domains]\label{cor:domains}
Let $c\in[1,2]$ and $\Delta=1-c^2/2$. If the full-plane statement of \cite[Theorem~1.1(3)]{OAI225} holds at
$c$ (Definition~\ref{def:O1}), then $\Delta\in\ICI$, and \cite[Theorems~1.3 and~1.4]{ADHLM} hold at $\Delta$
with the constant $\delta_0$ of \cite[Theorem~1.3]{ADHLM} allowed to depend on $\Delta$.
\end{corollary}

Corollary~\ref{cor:domains} is an implication between the results of three preprints and is only as strong
as they are. For $0<\Delta\le\frac12$ the construction of \cite{OAI225} uses the balanced sector; for
$-\frac12<\Delta\le0$ it uses the identification of Corollary~\ref{cor:ID}; for $-1\le\Delta\le-\frac12$ the
full-plane statement is the main theorem of \cite{DKLM} (which \cite{ADHLM} record for $-1<\Delta\le-\frac12$).

\subsection{Strategy of the proofs}\label{subsec:strategy}

\emph{Theorem~\ref{thm:smooth}.} We follow Sheffield's cluster-swapping argument
\cite[Chapter~8]{Sheffield}, which compares two Gibbs measures through independent samples
$\psi_1,\psi_2$ of each and their difference $D=\psi_2-\psi_1$. For a level $\ell$, exchanging the two
samples on a region where $D\ne\ell$, bounded by faces where $D=\ell$, preserves the nearest-neighbour
constraint. It preserves the joint weight only up to the diagonal interactions that straddle the
boundary of the region. Call a diagonal across which $D-\ell$ has the same sign, while $D=\ell$ on the
other diagonal, a \emph{saddle}: separating its two faces costs a factor $q=c^{-2}$. We pay for it with an
independent field of nonnegative integer \emph{residual energies} on the diagonals, in the spirit of
the coupling of Fortuin--Kasteleyn and Edwards--Sokal \cite{FK,EdwardsSokal}: separating a saddle lowers
its residual energy by one, so a saddle whose residual energy is $0$ cannot be separated and is an
\emph{open bridge}. The clusters of $\{D\ne\ell\}$ joined by open bridges are exactly the sets that can be
exchanged without changing the joint weight (Figure~\ref{fig:swap}). This is where the argument departs
from Sheffield's: his residual energies live on the nearest-neighbour edges, ours on the diagonals, and
clusters must be joined across saddles.

The swap identities sort the possible patterns of infinite clusters (Section~\ref{sec:swaps}):
\begin{itemize}
\item no infinite cluster at any level: then the two copies are exchangeable and $\mu_1=\mu_2$;
\item infinite clusters of one sign only, at every level: impossible;
\item a highest level with an infinite plus cluster, or a lowest level with an infinite minus cluster:
that level defines a canonical height, and both measures are smooth;
\item infinite clusters of both signs at every level: the remaining case.
\end{itemize}
In the remaining case we fold the pair (Section~\ref{sec:fold}): on alternate bands of levels the copies
are exchanged, so that the difference is folded into a strip (Figure~\ref{fig:fold}). The folded pair has
the same free energy as the original, so it is again an equilibrium state; since the six-vertex model
has hard constraints, we deduce that it is a Gibbs measure from the Lanford--Ruelle theorem for subshifts
of finite type~\cite{BGMT}. Each infinite cluster of the folded pair lies in a \emph{double band}, a pair
of adjacent bands, and a Burton--Keane argument~\cite{BurtonKeane} shows that there are finitely many.
If some double band carries an infinite cluster, the lowest such one defines a canonical height and both
measures are smooth; if none does, a symmetry of the folded pair gives a contradiction.

\emph{Theorem~\ref{thm:plane}.} In the spin representation in the form of \cite[Section~14]{DKLM}, the plane measure has infinitely
many nested open circuits around every face, with a Markov property across each circuit and a reflection
symmetry inside it. If $\Pp_c$ were the gradient of a Gibbs measure $\nu$ on heights, the height at a face
would be the height of an outer circuit plus a sum of increments whose signs are independent fair coin
flips given everything else, and anti-concentration~\cite{Erdos} would make its law spread out without
bound (Figure~\ref{fig:circuits}).

\subsection{Relation to earlier work}

\emph{Uniqueness.} At $c=1$ the six-vertex model is the uniform measure on graph homomorphisms, a
nearest-neighbour simply attractive model, and uniqueness of the zero-slope phase follows from
\cite[Theorem~9.1.1]{Sheffield}; Chandgotia, Peled, Sheffield and Tassy prove delocalisation and the
absence of translation-invariant Gibbs measures on heights there \cite{CPST}. At $c=2$ Glazman and Peled
prove uniqueness of the flat Gibbs state \cite[Corollary~2.1]{GlazmanPeled}, and for $c>2$ they prove that
the height function is localised: its extremal Gibbs states are Gibbs measures on heights, invariant
under parity-preserving translations \cite[Theorem~2]{GlazmanPeled}. A proof of uniqueness through
roughness must therefore use $c\le2$. For $1<c<2$, uniqueness of the zero-slope phase is asserted in
\cite{DKLM} (remark after (6)) and in \cite[Section~2.1]{Ryan}, in both cases by reference to Sheffield's
theory; Ryan's sketch regards the six-vertex potential as simply attractive and applies
\cite[Lemma~8.7.1]{Sheffield}. A remark of Lammers and Tassy after \cite[Theorem~13.16]{LammersTassy} states
that the six-vertex potential can be written as a simply attractive potential when
$c_+c_-\ge\max\{a_+a_-,b_+b_-\}$ in their notation, which reads $c\ge1$ when $a=b=1$; we do not know which
representation is intended, and Proposition~\ref{prop:notNN} shows that for $a=b=1$ it cannot use
nearest-neighbour interactions between face heights when $c\ne1$. We use the strict convexity proved in
\cite[Theorem~13.16]{LammersTassy} itself, not the remark. The planar arguments of
\cite[Chapter~9]{Sheffield} do not extend beyond nearest-neighbour interactions
\cite[Section~10.4.3]{Sheffield}; our proof extends the non-planar ones of Chapter~8. Cluster swapping has
recently been extended to spin models by van Engelenburg, Heeney and Lis \cite{vEHL}.

\emph{The plane measure.} Ergodicity of the full-plane spin measure is known \cite{GlazmanLammers}, and for
$c\in[\sqrt3,2]$ Lis proves that the torus measures have an ergodic limit \cite{Lis}
(Section~\ref{subsec:tail}). Delocalisation, in the form of variance growth, is proved by Duminil-Copin,
Karrila, Manolescu and Oulamara for $1\le c\le2$ \cite{DKMO} and by Glazman and Lammers
\cite{GlazmanLammers}, whose random walk of circuit heights \cite[Section~4]{GlazmanLammers} is also the
mechanism of our proof of roughness. Roughness in Sheffield's sense, that no Gibbs measure on heights has
gradient law $\Pp_c$, is what the proof of Theorem~\ref{thm:main} needs. Ryan states, citing Lammers and
Ott, that for $a,b\le c$ roughness in this sense is equivalent to delocalisation \cite[Section~2.1]{Ryan};
we give a direct proof.

\emph{Variational principles.} Lammers and Tassy prove that minimisers of the specific free energy are
Gibbs measures for a class of Lipschitz height models that includes the six-vertex model
\cite[Theorem~4.4]{LammersTassy}. We need the same conclusion for the folded pair of
Section~\ref{sec:fold}, which carries residual energies and a hard constraint between the two copies, and
obtain it from the Lanford--Ruelle theorem of \cite{BGMT}.

\subsection{Organisation}

Sections~\ref{sec:gradient}--\ref{sec:fold} prove Theorem~\ref{thm:smooth}, Section~\ref{sec:plane} proves
Theorem~\ref{thm:plane}, Section~\ref{sec:proofs} proves Theorem~\ref{thm:main} and Corollaries~\ref{cor:minimiser}
and~\ref{cor:ID}, and Section~\ref{sec:domains} treats the limit in domains.

\section{The six-vertex model as a gradient model}\label{sec:gradient}

This section places the six-vertex model in Sheffield's framework~\cite{Sheffield}. In a shifted height
variable the ice rule becomes a nearest-neighbour constraint and the weights become an interaction
along the diagonals of each vertex (Lemma~\ref{lem:weights}, Figure~\ref{fig:vertices}). This makes the
model a perturbed Lipschitz simply attractive potential, so Sheffield's variational principle applies
(Proposition~\ref{prop:LSAP}, Lemma~\ref{lem:SFE}); but for $c\ne1$ no nearest-neighbour potential has the
same specification (Proposition~\ref{prop:notNN}), so his uniqueness theorems do not apply. The last
subsection introduces the pairs with residual energies on which the swaps of Section~\ref{sec:swaps} act.

\subsection{Heights, blocks and weights}

The faces of $\Z^2$ form the set $F=\Z^2$, a face being indexed by its lower left corner. For $x\in F$
the \emph{block} $B(x)=\{x,x+e_1,x+e_2,x+e_1+e_2\}$ is the set of four faces around one vertex of
$\Z^2$. Its two \emph{diagonals} are $d^+_x=\{x,x+e_1+e_2\}$ and $d^-_x=\{x+e_1,x+e_2\}$; $\Diag$ is the
set of all diagonals and $d^\perp$ denotes the other diagonal of the block of $d$. Faces are
\emph{NN-adjacent} if $|x-y|_1=1$, and \emph{$*$-adjacent} if they are NN-adjacent or form a diagonal.

Fix the parity convention $h(x)\equiv x_1+x_2\pmod2$ and put $\psi(x):=(h(x)+x_1+x_2)/2$, the
representation of \cite[Section~4.4]{LammersTassy}. Let $\Omega$ be the set of $\psi:F\to\Z$ with
$\psi(x+e_i)-\psi(x)\in\{0,1\}$ for all $x$ and $i=1,2$. Height functions of arrow configurations and
elements of $\Omega$ correspond bijectively up to additive constants, and arrow configurations
correspond to gradients of elements of $\Omega$, equivariantly under translations. For
$\psi\in\Omega$ and a diagonal $d$ put
\[
\mathsf a(\psi;d^+_x):=\ind{\psi(x+e_1+e_2)-\psi(x)=1},\qquad \mathsf a(\psi;d^-_x):=\ind{\psi(x+e_2)=\psi(x+e_1)} ;
\]
in both cases $\mathsf a(\psi;d)=1$ exactly when $h$ takes the same value on the two faces of $d$.

\begin{lemma}[Vertex weights]\label{lem:weights}
In every block $\mathsf a(\psi;d^+_x)+\mathsf a(\psi;d^-_x)\in\{1,2\}$, and the weight of the vertex surrounded by
$B(x)$ is
\[
w_x(\psi)=c^{\,\mathsf a(\psi;d^+_x)+\mathsf a(\psi;d^-_x)-1}.
\]
\end{lemma}

\begin{proof}
Going around the vertex, the height makes four steps $\pm1$ with sum zero. If the steps alternate in
sign, the heights are $m,m+1,m,m+1$, both diagonal pairs are equal, and these are the two
configurations in which the horizontal arrows both point in or both point out. Otherwise the heights
are $m,m+1,m+2,m+1$ up to rotation, one diagonal pair is equal and the other differs by $2$, and the
weight is $1$.
\end{proof}

This is the form of the weight used in \cite[(248)]{DKLM}, where the weight of a configuration is $c$ to the
number of diagonals across which the height is constant.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >={Stealth[length=1.6mm]}, font=\scriptsize]
\foreach \i/\L/\R/\B/\T/\nw/\ne/\sw/\se/\w/\dg in {
  0/1/1/1/1/1/0/0/-1/1/{\scriptsize NE$=$SW},
  1/-1/-1/-1/-1/-1/0/0/1/1/{\scriptsize NE$=$SW},
  2/1/1/-1/-1/1/2/0/1/1/{\scriptsize NW$=$SE},
  3/-1/-1/1/1/-1/-2/0/-1/1/{\scriptsize NW$=$SE},
  4/1/-1/-1/1/1/0/0/1/c/{\scriptsize both},
  5/-1/1/1/-1/-1/0/0/-1/c/{\scriptsize both}}{
  \pgfmathsetmacro{\x}{2.35*\i}
  \draw[->, line width=0.7pt] ({\x-0.44-0.36*\L},0) -- ({\x-0.44+0.36*\L},0);
  \draw[->, line width=0.7pt] ({\x+0.44-0.36*\R},0) -- ({\x+0.44+0.36*\R},0);
  \draw[->, line width=0.7pt] (\x,{-0.44-0.36*\B}) -- (\x,{-0.44+0.36*\B});
  \draw[->, line width=0.7pt] (\x,{0.44-0.36*\T}) -- (\x,{0.44+0.36*\T});
  \fill (\x,0) circle (1.1pt);
  \node at ({\x-0.42},0.42) {$\nw$};
  \node at ({\x+0.42},0.42) {$\ne$};
  \node at ({\x-0.42},-0.42) {$\sw$};
  \node at ({\x+0.42},-0.42) {$\se$};
  \node at (\x,-1.12) {weight $\w$};
  \node[black!65] at (\x,-1.45) {equal: \dg};
}
\end{tikzpicture}
\caption{The six vertex configurations with $a=b=1$, and the heights of the four surrounding faces,
normalised to $0$ on the lower left face (the face to the left of an arrow is one unit higher). A
vertex has weight $c$ exactly when the heights are equal across both diagonals of its block, and weight
$1$ when they are equal across one diagonal only (Lemma~\ref{lem:weights}). In height coordinates the
weight is therefore an interaction along the diagonals, not between neighbouring faces.}
\label{fig:vertices}
\end{figure}

For a finite set $\Lambda\subset F$ and $\psi\in\Omega$, let $\gamma_\Lambda(\cdot\mid\psi)$ be the
probability measure on the elements of $\Omega$ that agree with $\psi$ off $\Lambda$, with weights
proportional to $\prod_{x:\,B(x)\cap\Lambda\ne\emptyset}w_x$. The kernels $\gamma_\Lambda$ form the
\emph{six-vertex specification}; they commute with adding a constant to $\psi$. A \emph{Gibbs measure on
heights} is a probability measure $\nu$ on $\Omega$ with $\nu\gamma_\Lambda=\nu$ for every finite
$\Lambda$. A \emph{gradient Gibbs measure} is a probability measure $\mu$ on gradient configurations
$\nabla\psi$ (equivalently, on arrow configurations) with $\mu\gamma_\Lambda=\mu$ for every finite
$\Lambda$, where $\gamma_\Lambda$ acts on $\psi$ modulo constants. A gradient Gibbs measure is
\emph{smooth} if it is the gradient law of a Gibbs measure on heights, and \emph{rough} otherwise
\cite[p.~10]{Sheffield}.

\subsection{Sheffield's framework}

\begin{proposition}[A perturbed Lipschitz simply attractive potential]\label{prop:LSAP}
For every $c>0$ the six-vertex specification is, in the variable $\psi$ with values in $\Z$, the
gradient specification of a perturbed Lipschitz simply attractive potential in the sense of
\cite[Section~1.1.4]{Sheffield}.
\end{proposition}

\begin{proof}
Fix $K>2|\log c|$. Let $\Phi$ be the nearest-neighbour potential whose pair function on each pair
$(x,x+e_i)$ is $V(t)=K$ for $t\in[0,1]$ and $V(t)=+\infty$ otherwise. It is positive, convex and
invariant under $\Z^2$, and it confines $\psi(x+e_i)-\psi(x)$ to $[0,1]$, hence to $\{0,1\}$: a
Lipschitz simply attractive potential. Let $\Psi$ assign to every diagonal $d$ the energy
$-\log c\cdot \mathsf a(\psi;d)$. By Lemma~\ref{lem:weights}, the exponential of minus the sum of $\Psi$ over
the two diagonals of a block is $c$ times the vertex weight, so $\Phi+\Psi$ has the six-vertex
specification. The potential $\Psi$ has finite range and is invariant under $\Z^2$, and $\Phi$
strictly dominates it: for a finite nonempty $\Lambda$ and a configuration of finite $\Phi$-energy,
the $\Phi$-energy of the pairs meeting $\Lambda$ is at least $2K|\Lambda|$, since every face of
$\Lambda$ is the lower endpoint of two nearest-neighbour pairs, while the $\Psi$-energy of the pairs
meeting $\Lambda$ is at most $4|\log c|\,|\Lambda|$ in absolute value, since every face lies in four
diagonals. The ratio is at most $2|\log c|/K<1$.
\end{proof}

\begin{proposition}[Not a nearest-neighbour model in heights]\label{prop:notNN}
For every $c\ne1$, no nearest-neighbour gradient potential on the heights of faces has the
six-vertex specification. For $c=1$ the six-vertex model is a Lipschitz simply attractive potential.
\end{proposition}

\begin{proof}
Let $x$ be a face whose four neighbours have height $m$; then $h(x)\in\{m-1,m+1\}$. Each of the four
vertices of $x$ is surrounded by $x$, two of these neighbours, which are diagonal to each other and
have equal heights, and one face $y$ diagonal to $x$. By Lemma~\ref{lem:weights} its weight is $c$ if
$h(x)=h(y)$ and $1$ otherwise. If $k_+$ and $k_-$ of the four diagonal faces have heights $m+1$ and
$m-1$, then, given the configuration outside $x$, the ratio of the probabilities of $h(x)=m+1$ and
$h(x)=m-1$ is $c^{k_+-k_-}$. Both $k_+=4$ and $k_-=4$ occur: take all faces of the parity class of $x$
other than $x$ at height $m+1$, respectively $m-1$, and all faces of the other class at height $m$.
For a nearest-neighbour potential the conditional law of $h(x)$ depends only on the heights of its
four neighbours, so the ratio would be the same in the two cases, forcing $c^4=c^{-4}$. For $c=1$ we
have $\Psi=0$ in the proof of Proposition~\ref{prop:LSAP}.
\end{proof}

\subsection{Free energy}\label{subsec:FE}

Let $\mathbb X$ be the subshift of finite type on the alphabet $\{0,1\}^2$ (the two increments of
$\psi$ at a face) whose configurations are those in which the signed cyclic sum of the four increments
around every block vanishes, that is, the gradients of elements of $\Omega$; its constraint involves
the faces $x$, $x+e_1$ and $x+e_2$. For a
translation-invariant probability measure $\mu$ on $\mathbb X$ put
\[
P(\mu):=\mathsf h(\mu)+\mu(\log w_0),\qquad P^*:=\sup_\mu P(\mu),
\]
with $\mathsf h(\mu)$ the Kolmogorov--Sinai entropy of the $\Z^2$-action. We call $\mu$ an
\emph{equilibrium state} if $P(\mu)=P^*$. Sheffield's \emph{specific free energy} $\SFE$ and
\emph{surface tension} $\sigma_c(u)$, the infimum of $\SFE$ over translation-invariant gradient
measures of slope $u$, are defined in \cite[Section~2.3 and Chapter~4]{Sheffield}.

\begin{lemma}[Free energy and equilibrium states]\label{lem:SFE}\leavevmode
\begin{enumerate}
\item[(i)] For translation-invariant measures supported on admissible configurations,
$\SFE(\mu)=-P(\mu)+\mathrm{const}$ with a constant that does not depend on $\mu$.
\item[(ii)] $\sigma_c$ is convex and even, and $\sigma_c(0)=\min_u\sigma_c(u)=-P^*+\mathrm{const}$. Hence
$\SFE(\mu)=\sigma_c(0)$ if and only if $\mu$ is an equilibrium state.
\item[(iii)] Every gradient Gibbs measure of the six-vertex model that is invariant and ergodic under
the translations of $\Z^2$ and has slope $0$ is an equilibrium state.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Sheffield defines $\SFE(\mu)$ as the limit of $|\Lambda_n|^{-1}$ times the relative entropy of the
restriction of $\mu$ to $\Lambda_n$ with respect to $e^{-H^\circ_{\Lambda_n}}$ times counting measure
\cite[Section~2.3]{Sheffield}. For a measure on admissible configurations this is the Shannon entropy
of the gradient pattern on $\Lambda_n$ with a minus sign, plus $\mu(H^\circ_{\Lambda_n})$, and
$H^\circ_{\Lambda_n}=K\cdot\#\{\text{NN pairs in }\Lambda_n\}-\log c\cdot\#\{d\subset\Lambda_n:\mathsf a(\psi;d)=1\}$
in the notation of Proposition~\ref{prop:LSAP}. Dividing by $|\Lambda_n|$ gives
$\SFE(\mu)=-P(\mu)+2K-\log c$.
(ii) $\SFE$ is affine, so $\sigma_c$ is convex \cite[Chapter~4]{Sheffield}. The map
$\psi\mapsto-\psi+x_1+x_2$, that is $h\mapsto-h$, preserves $\Omega$ and every $w_x$ and reverses the
slope, so $\sigma_c$ is even and $\sigma_c(0)\le\sigma_c(u)$ for all $u$. The infimum of $\SFE$ over
all translation-invariant measures is $\inf_u\sigma_c(u)=\sigma_c(0)$, which is $-P^*$ plus the
constant of~(i).
(iii) By Proposition~\ref{prop:LSAP}, \cite[Theorem~6.3.1]{Sheffield} applies: an ergodic gradient
Gibbs measure of finite slope $u$ has $\SFE=\sigma_c(u)$. (Slope $0$ is $(\frac12,\frac12)$ in the coordinates
$\psi$, an interior point of the set $U_\Phi=(0,1)^2$ of slopes of finite surface tension.) With $u=0$ and~(ii) the measure is an
equilibrium state.
\end{proof}

\subsection{Triples: pairs with residual energies}\label{subsec:triples}

From now on until the end of Section~\ref{sec:fold}, $c>1$ and $q:=c^{-2}\in(0,1)$.

Sheffield compares two Gibbs measures through triplets made of two independent samples and an
independent field of residual energies on the edges \cite[Sections~8.1.3 and~8.3]{Sheffield}. For the
six-vertex model the interaction lives on the diagonals, so the residual energies do too, and since the
weight on a diagonal takes two values, an integer-valued residual energy suffices. Its role is the one of
the edge variable in the Edwards--Sokal coupling: given the two samples, it decides which diagonals may
be cut by a swap without changing the joint weight (Lemma~\ref{lem:FKswap}).

A \emph{triple} is $\om=(\psi_1,\psi_2,n)$ with $\psi_1,\psi_2\in\Omega$ and $n:\Diag\to\Z_{\ge0}$, taken
modulo the common shifts $(\psi_1,\psi_2)\mapsto(\psi_1+t,\psi_2+t)$, so that the \emph{difference}
$D:=\psi_2-\psi_1$ is an \emph{honest} integer-valued function, not only a gradient. A \emph{lift} of a
gradient triple $(\nabla\psi_1,\nabla\psi_2,n)$ is a triple with these gradients; its lifts differ by the
shifts $(\psi_1,\psi_2)\mapsto(\psi_1,\psi_2+t)$, $t\in\Z$. Let $\Om$ be the space of triples. The number
$n_d$ is the \emph{residual energy} of the diagonal $d$, and we put
\[
\tau_d(\om):=n_d-\tfrac12\bigl(\mathsf a(\psi_1;d)+\mathsf a(\psi_2;d)\bigr).
\]
Let $\pi$ be the product over $\Diag$ of the geometric law $\pi_0(j)=(1-q)q^j$, $j\ge0$. For finite
$\Lambda\subset F$ let $E(\Lambda)$ be the set of diagonals with a face in $\Lambda$, and let
$\gb_\Lambda(\cdot\mid\om)$ be the kernel that resamples $\psi_1$ and $\psi_2$ on $\Lambda$ from
$\gamma_\Lambda(\cdot\mid\psi_1)\otimes\gamma_\Lambda(\cdot\mid\psi_2)$ and $n$ on $E(\Lambda)$ from
$\pi$. Since $c^{\mathsf a}q^n=q^{n-\mathsf a/2}$, the density of $\gb_\Lambda(\cdot\mid\om)$ on the countable set of
triples that agree with $\om$ off $(\Lambda,E(\Lambda))$ is proportional to
\begin{equation}\label{eq:density}
\prod_{d\in E(\Lambda)}q^{\tau_d}.
\end{equation}
If $\mu_1,\mu_2$ are gradient Gibbs measures, the law $\mub:=\mu_1\otimes\mu_2\otimes\pi$ of the
\emph{gradient triple} $(\nabla\psi_1,\nabla\psi_2,n)$ is invariant under every $\gb_\Lambda$.

\section{Swaps and the case distinction}\label{sec:swaps}

This section is the six-vertex form of Sheffield's cluster swapping \cite[Sections~8.1--8.5]{Sheffield}.
Subsection~\ref{subsec:localcomb} records what the difference of two height functions looks like around a
vertex. Subsection~\ref{subsec:FKswaps} defines the clusters that can be swapped and shows that swapping
them preserves the joint law (Figure~\ref{fig:swap}); the new ingredient is the role of the saddles.
Subsections~\ref{subsec:pairs} and~\ref{subsec:cases} turn this into identities for pairs of Gibbs
measures and use them to sort the possible patterns of infinite clusters: all but one pattern either
cannot occur or makes both measures smooth. The remaining pattern is treated in Section~\ref{sec:fold}.

\subsection{Local combinatorics}\label{subsec:localcomb}

\begin{lemma}\label{lem:lattice}
If $\psi,\psi'\in\Omega$, then $\psi\vee\psi'$ and $\psi\wedge\psi'$ are in $\Omega$.
\end{lemma}

\begin{proof}
For $\alpha,\beta\in\{0,1\}$, $\max(s+\alpha,t+\beta)-\max(s,t)\in\{0,1\}$, and likewise for the minimum.
\end{proof}

\begin{lemma}[Difference of two admissible functions]\label{lem:diff}\leavevmode
Let $\psi_1,\psi_2\in\Omega$ and $D=\psi_2-\psi_1$.
\begin{enumerate}
\item[(i)] $|D(x)-D(y)|\le1$ for NN-adjacent faces, and $\le2$ for the two faces of a diagonal.
\item[(ii)] Let $d=\{x,y\}$ be a diagonal, $\ell\in\Z$, and suppose $D=\ell$ on $d^\perp$. If
$D(x)=D(y)=\ell+s$ with $s\in\{+1,-1\}$ ($d$ is an \emph{$\ell$-saddle of sign $s$}), then
$\mathsf a(\psi_1;d)=\mathsf a(\psi_2;d)=1$. If $\{D(x),D(y)\}=\{\ell+1,\ell-1\}$ ($d$ is \emph{$\ell$-monotone}), then
$\mathsf a(\psi_1;d)=\mathsf a(\psi_2;d)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is immediate. (ii) Go around the block in the cyclic order $x,z,y,z'$ with $d^\perp=\{z,z'\}$. Let
$\varepsilon_1,\dots,\varepsilon_4\in\{\pm1\}$ be the steps of $h_1=2\psi_1-x_1-x_2$; the steps of $h_2$ are
$\varepsilon_i+2\delta_i\in\{\pm1\}$, where the $\delta_i$ are the steps of $D$. For a saddle,
$\delta=(-s,s,-s,s)$, which forces $\varepsilon=(s,-s,s,-s)$: both $h_1$ and $h_2$ alternate, so both are
equal across $d$. For the monotone pattern $D=(\ell+1,\ell,\ell-1,\ell)$ along $x,z,y,z'$,
$\delta=(-1,-1,1,1)$, which forces $\varepsilon=(1,1,-1,-1)$, so $h_1(y)=h_1(x)+2$ and $h_2(y)=h_2(x)-2$.
\end{proof}

For $\ell\in\Z$ and $A\subset F$ let $s^\ell_A(\psi_1,\psi_2)=(\psi_1',\psi_2')$ be given by
$(\psi_1',\psi_2')(x)=(\psi_2(x)-\ell,\psi_1(x)+\ell)$ for $x\in A$ and $(\psi_1',\psi_2')(x)=(\psi_1,\psi_2)(x)$
otherwise. Then $D'-\ell=-(D-\ell)$ on $A$, and $s^\ell_A$ acts trivially on faces where $D=\ell$. Call $A$
\emph{$\ell$-separated} if there is no NN-adjacent pair $x\in A$, $y\notin A$ with $D(x)\ne\ell\ne D(y)$.

\begin{lemma}[Admissibility of a swap]\label{lem:swapadm}\leavevmode
\begin{enumerate}
\item[(i)] $s^\ell_A(\psi_1,\psi_2)\in\Omega\times\Omega$ if and only if $A$ is $\ell$-separated.
\item[(ii)] If $A$ is $\ell$-separated, then for every diagonal $d$ the number
$\chi_d:=[\mathsf a(\psi_1';d)+\mathsf a(\psi_2';d)]-[\mathsf a(\psi_1;d)+\mathsf a(\psi_2;d)]$ equals $-2$ if $d$ is an $\ell$-saddle with
exactly one face in $A$, $+2$ if $d$ is $\ell$-monotone with exactly one face in $A$, and $0$
otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $D_\ell=D-\ell$. (i) Let $u\in A$, $v\notin A$ be NN-adjacent with $v=u+e_i$ (the case $v=u-e_i$
is symmetric), and $\eta=\psi_1(v)-\psi_1(u)\in\{0,1\}$. Then $\psi_1'(v)-\psi_1'(u)=\eta-D_\ell(u)$ and
$\psi_2'(v)-\psi_2'(u)=\eta+D_\ell(v)$, while $\psi_2(v)-\psi_2(u)=\eta+D_\ell(v)-D_\ell(u)\in\{0,1\}$. If
$D_\ell(u)=0$ or $D_\ell(v)=0$, the new increments are the old ones, in the same or the exchanged order.
If both are nonzero, they have the same sign by Lemma~\ref{lem:diff}(i), so the two new increments
differ by at least $2$ and cannot both lie in $\{0,1\}$. Pairs inside $A$ or inside its complement keep
their increments up to exchange.
(ii) If both faces of $d$ are in $A$, the copies are exchanged on $d$ up to the common shift $\ell$; if
neither is, nothing changes; in both cases $\chi_d=0$. Let $x\in A$, $y\notin A$. If $D_\ell(x)=0$
nothing changes at $x$, and if $D_\ell(y)=0$ then $\psi_1'=\psi_2-\ell$ and $\psi_2'=\psi_1+\ell$ on both faces
of $d$; in both cases $\chi_d=0$. If both are nonzero, let $z\in d^\perp$. If $D_\ell(z)\ne0$, separation
applied to the NN pairs $\{x,z\}$ and $\{z,y\}$ puts $z$ and then $y$ in $A$, a contradiction. So
$D_\ell=0$ on $d^\perp$ and $|D_\ell(x)|=|D_\ell(y)|=1$: $d$ is an $\ell$-saddle or $\ell$-monotone, and the swap
at $x$ turns one into the other. Lemma~\ref{lem:diff}(ii) gives $\mathsf a$-sums $2$ and $0$ respectively.
\end{proof}

\subsection{FK clusters and swaps}\label{subsec:FKswaps}

For a triple $\om$ and $\ell\in\Z$ let $G_\ell(\om)$ be the graph whose vertices are the faces with
$D\ne\ell$, with an edge between NN-adjacent vertices (they then have the same sign of $D-\ell$), and
with an edge, an \emph{open bridge}, for every $\ell$-saddle $d$ with $n_d=0$. Its components are the
\emph{FK clusters at level $\ell$}, plus or minus according to the sign of $D-\ell$ on them. An $\ell$-saddle
with $n_d=0$ is \emph{open} and one with $n_d\ge1$ is \emph{closed}: by Lemma~\ref{lem:FKswap} below, a swap can
separate the two faces of a closed saddle, at the price of lowering $n_d$ by one, but not those of an open
one.
For a nearest-neighbour hard-constraint potential, such as the six-vertex model at $c=1$, Sheffield's
open clusters \cite[Section~8.1.3]{Sheffield} are the components of $\{D\ne\ell\}$; the open bridges are what
the diagonal interaction adds.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=0.52cm, y=0.52cm, font=\scriptsize]
\newcommand*{\plusface}[2]{\fill[blue!22] (#1,#2) rectangle ++(1,1); \node at (#1+0.5,#2+0.5) {$+$};}
\newcommand*{\minusface}[2]{\fill[red!22] (#1,#2) rectangle ++(1,1); \node at (#1+0.5,#2+0.5) {$-$};}
\newcommand*{\panelgrid}[1]{\draw[black!30, line width=0.3pt, shift={(#1,0)}, step=1] (0,0) grid (8,6);}
\foreach \c/\r in {1/4,2/4,1/3,2/3,7/3,3/2,7/2,1/1,2/1,1/0,2/0}{\plusface{\c}{\r}}
\foreach \c/\r in {4/4,5/4,4/3,5/3,5/1,6/1,5/0,6/0}{\minusface{\c}{\r}}
\panelgrid{0}
\foreach \c/\r in {1/4,2/4,1/3,2/3,3/2}{\draw[line width=1.1pt] (\c,\r) rectangle ++(1,1);}
\draw[line width=1.6pt] (2.72,3.28) -- (3.28,2.72);
\draw[line width=0.8pt, dash pattern=on 1.8pt off 1.4pt] (3.28,2.28) -- (2.72,1.72);
\node at (4,-0.7) {(a) level $\ell$ of $\bar\omega$};
\node at (2.0,5.5) {$A$};
\draw[->, line width=0.8pt] (8.8,2.7) -- (10.6,2.7) node[midway, above] {$\Sigma^\ell_A$};
\begin{scope}[shift={(11.4,0)}]
\foreach \c/\r in {7/3,7/2,1/1,2/1,1/0,2/0}{\plusface{\c}{\r}}
\foreach \c/\r in {1/4,2/4,1/3,2/3,3/2,4/4,5/4,4/3,5/3,5/1,6/1,5/0,6/0}{\minusface{\c}{\r}}
\draw[black!30, line width=0.3pt, step=1] (0,0) grid (8,6);
\foreach \c/\r in {1/4,2/4,1/3,2/3,3/2}{\draw[line width=1.1pt] (\c,\r) rectangle ++(1,1);}
\draw[line width=1.6pt] (2.72,3.28) -- (3.28,2.72);
\draw[line width=0.6pt, black!45, dash pattern=on 0.6pt off 1.2pt] (3.28,2.28) -- (2.72,1.72);
\draw[line width=0.8pt, dash pattern=on 1.8pt off 1.4pt] (3.72,2.72) -- (4.28,3.28);
\node at (4,-0.7) {(b) after the swap};
\end{scope}
\end{tikzpicture}
\caption{FK clusters at level $\ell$ for a pair of height functions with difference $D$. Faces with
$D>\ell$ are marked $+$, faces with $D<\ell$ are marked $-$, and blank faces have $D=\ell$. Two faces of
a diagonal across which $D-\ell$ has the same sign, while $D=\ell$ on the other diagonal, form a
\emph{saddle}. Separating the two faces of a saddle costs a factor $q=c^{-2}$ in the joint weight, paid
by lowering the residual energy of the diagonal by one; so a saddle with residual energy $0$ cannot be
separated and is an \emph{open bridge} (thick line), and otherwise it is \emph{closed} (dashed). In (a)
the outlined set $A$ is an FK cluster: four faces at the top left and the face reached through the open
bridge; the closed saddle below does not join it to the cluster there. In (b) the two copies are
exchanged on $A$, which reverses the sign of $D-\ell$ there. The open bridge inside $A$ is unaffected.
The closed saddle of (a) has become a diagonal across which $D-\ell$ changes sign (dotted), and its
residual energy was lowered by one. Conversely, the diagonal between $A$ and the minus block, across
which $D-\ell$ changed sign in (a), has become a saddle whose residual energy was raised by one, so it is
closed (dashed, right). The joint weight is unchanged (Lemma~\ref{lem:FKswap}).}
\label{fig:swap}
\end{figure}

\begin{lemma}[FK swap]\label{lem:FKswap}
Let $A$ be a union of FK clusters at level $\ell$ of $\om$, and define
$\Sigma^\ell_A(\om):=(s^\ell_A(\psi_1,\psi_2),n')$ with $n'_d:=n_d+\chi_d/2$. Then:
\begin{enumerate}
\item[(i)] $\Sigma^\ell_A(\om)$ is a triple, that is $n'\ge0$, and $\tau_d$ is unchanged for every $d$;
\item[(ii)] $G_\ell(\Sigma^\ell_A\om)=G_\ell(\om)$ as graphs, with the sign reversed exactly on $A$;
\item[(iii)] $\Sigma^\ell_A$ is an involution on the set of triples for which $A$ is a union of FK
clusters at level $\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
$A$ is $\ell$-separated, so Lemma~\ref{lem:swapadm} applies. (i) $\chi_d=-2$ only at $\ell$-saddles with
exactly one face in $A$; such a saddle is not an open bridge, so $n_d\ge1$ and $n'_d=n_d-1\ge0$. The
definition of $n'$ makes $\tau$ invariant. (ii) The vertex set and the NN edges depend only on
$\{D=\ell\}$. An open bridge of $\om$ has both faces in $A$ or both outside, stays an $\ell$-saddle and
keeps $n=0$. A saddle with exactly one face in $A$ becomes monotone. A monotone diagonal with exactly one
face in $A$ becomes a saddle with $n'=n+1\ge1$, a closed one. All other saddles keep their $n$. (iii)
follows from (ii) and the formula for $n'$.
\end{proof}

The next lemma is the six-vertex form of \cite[Lemmas~8.1.5 and~8.1.6]{Sheffield}.

\begin{lemma}[Finite swaps preserve the kernel]\label{lem:finiteswap}
Let $\Lambda$ be finite, $\ell\in\Z$, and let $\om\mapsto A(\om)$ be a rule that selects a union of FK
clusters at level $\ell$ contained in $\Lambda$ and depends only on $G_\ell(\om)$ and on the restriction
of $\om$ to the complement of $(\Lambda,E(\Lambda))$. Then $\Theta(\om):=\Sigma^\ell_{A(\om)}(\om)$ is an
involution that changes $\om$ only on $(\Lambda,E(\Lambda))$, and
$\gb_\Lambda(\Theta^{-1}(\cdot)\mid\om)=\gb_\Lambda(\cdot\mid\om)$ for every $\om$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:FKswap}, $A(\Theta\om)=A(\om)$, $\Theta$ is an involution of the set of triples that
agree with $\om$ off $(\Lambda,E(\Lambda))$, and it preserves \eqref{eq:density}.
\end{proof}

We use two rules: ``the FK cluster at level $\ell$ of a given face, if it is contained in $\Lambda$'',
and ``all FK clusters at level $\ell$ contained in $\Lambda$''.

\begin{lemma}[Monotonicity in the level]\label{lem:levels}
If $C$ is a plus FK cluster at level $\ell$ and $\ell'<\ell$, then $C$ is contained in one plus FK
cluster at level $\ell'$. If $C$ is a minus FK cluster at level $\ell$ and $\ell'>\ell$, then $C$ is
contained in one minus FK cluster at level $\ell'$.
\end{lemma}

\begin{proof}
Consider the minus case. Faces of $C$ have $D<\ell<\ell'$, and NN edges of $C$ are NN edges at level
$\ell'$. An open bridge $\{u,v\}$ of $C$ has $D=\ell$ on $d^\perp=\{z,z'\}$, and $D(z)=\ell<\ell'$, so
$u,z,v$ is an NN path in $G_{\ell'}$.
\end{proof}

\subsection{Pairs of Gibbs measures}\label{subsec:pairs}

Lemmas~\ref{lem:MM}--\ref{lem:exch} and Proposition~\ref{prop:onesided} below are the six-vertex forms of the
corresponding steps of \cite[Sections~8.4--8.5]{Sheffield}. Sheffield fixes the height of one copy; we
instead average over all relative heights of the two copies with the $\sigma$-finite measure $\MM$, which
makes the levels interchangeable.

In this subsection $\mu_1,\mu_2$ are translation-invariant gradient Gibbs measures and
$\mub=\mu_1\otimes\mu_2\otimes\pi$. For a gradient triple and $j\in\Z$ let $\om^{(j)}\in\Om$ be the triple
with $D(0)=j$, and let
\[
\MM:=\sum_{j\in\Z}\operatorname{law}(\om^{(j)}),
\]
a $\sigma$-finite measure on $\Om$ whose restriction to $\{D(0)=j\}$ is a copy of $\mub$ for every $j$.
Let $V_t$ be the vertical shift $(\psi_1,\psi_2,n)\mapsto(\psi_1,\psi_2+t,n)$. An event $E\subset\Om$ is
\emph{robust} if it is invariant under every $V_t$, under translations, and under every change of the
triple on finitely many faces and diagonals.

\begin{lemma}[The measure $\MM$]\label{lem:MM}\leavevmode
\begin{enumerate}
\item[(i)] $\MM$ is invariant under translations and under every $V_t$; for a $V$-invariant event $E$,
$\MM(E\cap\{D(0)=j\})=\mub(E)$ for every $j$.
\item[(ii)] $\MM\gb_\Lambda=\MM$ for every finite $\Lambda$.
\item[(iii)] If $\Theta:\Om\to\Om$ is measurable and $\gb_\Lambda(\Theta^{-1}(\cdot)\mid\om)=\gb_\Lambda(\cdot\mid\om)$
for every $\om$ and some finite $\Lambda$, then $\MM\circ\Theta^{-1}=\MM$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\MM=\sum_j\operatorname{law}(\text{lift with }D(x)=j)$ for any face $x$. (ii) Fix a face $b\notin\Lambda$
and write $\MM=\sum_j\MM_j$ with $\MM_j$ the law of the lift with $D(b)=j$. Resampling in $\Lambda$ does
not change $D(b)$, and $\mub$ is invariant under $\gb_\Lambda$. (iii)
$\MM(f\circ\Theta)=\int\MM(\dd\om)\,\gb_\Lambda(f\circ\Theta\mid\om)=\int\MM(\dd\om)\,\gb_\Lambda(f\mid\om)=\MM(f)$
for $f\ge0$.
\end{proof}

\begin{lemma}[Swap identity]\label{lem:swapid}
Let $\ell\in\Z$, $k\ge1$, $E$ robust, and let $C_\ell(0)$ be the FK cluster at level $\ell$ of the face
$0$. Then
\[
\MM\bigl(D(0)=\ell+k,\ |C_\ell(0)|<\infty,\ E\bigr)=\MM\bigl(D(0)=\ell-k,\ |C_\ell(0)|<\infty,\ E\bigr).
\]
\end{lemma}

\begin{proof}
Let $\Theta_N$ swap $C_\ell(0)$ at level $\ell$ if it is contained in $\Lambda_N:=[-N,N]^2$ and do nothing
otherwise. By Lemmas~\ref{lem:finiteswap} and~\ref{lem:MM}(iii), $\MM\circ\Theta_N^{-1}=\MM$. The map
$\Theta_N$ is an involution, preserves $E$ and the event $\{C_\ell(0)\subset\Lambda_N\}$
(Lemma~\ref{lem:FKswap}(ii)), and maps $D(0)-\ell$ to its negative on that event. Hence the identity
holds with $\{C_\ell(0)\subset\Lambda_N\}$ in place of $\{|C_\ell(0)|<\infty\}$; both sides are at most
$1$, and we let $N\to\infty$.
\end{proof}

\begin{lemma}[No infinite cluster implies exchangeability]\label{lem:exch}
Let $E$ be robust and suppose that $\MM$-almost everywhere on $E$ all FK clusters at level $0$ are
finite. Then $\mub(g\circ\mathrm{Ex};E)=\mub(g;E)$ for every bounded local function $g$ of the gradient pair, where
$\mathrm{Ex}$ exchanges the two copies. If moreover $\mu_1,\mu_2$ are ergodic and $\mub(E)>0$, then $\mu_1=\mu_2$.
\end{lemma}

\begin{proof}
Let $\Theta_N$ swap all FK clusters at level $0$ contained in $\Lambda_N$; then $\MM\circ\Theta_N^{-1}=\MM$ and
$\Theta_N$ preserves $E$. Fix $j_0$ and put $f:=g\cdot\ind{D(0)=j_0}$, so that $\MM(f\circ\Theta_N;E)=\MM(f;E)$.
For $\MM$-almost every $\om\in E$, the finitely many clusters that meet the window of $g$ or contain $0$
are finite, so for large $N$ the triple $\Theta_N(\om)$ coincides on that window with the full exchange
$(\psi_2,\psi_1,n)$; when every cluster is swapped, no diagonal has exactly one swapped face among two
faces with $D\ne0$, so $n$ is unchanged. Since $|f\circ\Theta_N|\le\|g\|\,\ind{|D(0)|=|j_0|}$, which is
$\MM$-integrable, dominated convergence gives $\MM(g\circ\mathrm{Ex}\cdot\ind{D(0)=-j_0};E)=\MM(g\cdot\ind{D(0)=j_0};E)$,
which by Lemma~\ref{lem:MM}(i) is the first claim. For the second take $g=g_1(\nabla\psi_1)$. Then
$\mub(g_1(\nabla\psi_1);E)=\int\mu_1(\dd\psi_1)\,g_1(\psi_1)\,u(\psi_1)$ with $u(\psi_1)$ the
$(\mu_2\otimes\pi)$-measure of the section of $E$, a translation-invariant function, hence $\mu_1$-almost
surely equal to $\mub(E)$; likewise $\mub(g_1(\nabla\psi_2);E)=\mub(E)\,\mu_2(g_1)$. So
$\mu_1(g_1)=\mu_2(g_1)$.
\end{proof}

\subsection{The case distinction}\label{subsec:cases}

The classification below follows \cite[Section~8.5]{Sheffield}; the measure $\MM$ of the previous
subsection, which makes the levels exchangeable, lets us state it without fixing a height.

For $\om\in\Om$ let $I^+(\om)$ (resp.\ $I^-(\om)$) be the set of levels $\ell$ at which $G_\ell(\om)$ has
an infinite plus (resp.\ minus) cluster. By Lemma~\ref{lem:levels}, $I^+$ is a down-set and $I^-$ an
up-set of $\Z$. Put
\[
\begin{aligned}
E_\emptyset&:=\{I^+=\emptyset=I^-\}, & E_{\mathrm{top}}&:=\{I^+\ne\emptyset,\ \sup I^+<\infty\}, &
E_{\mathrm{bot}}&:=\{I^-\ne\emptyset,\ \inf I^->-\infty\},\\
E_+&:=\{I^+=\Z,\ I^-=\emptyset\}, & E_-&:=\{I^+=\emptyset,\ I^-=\Z\}, & E_{\Z\Z}&:=\{I^+=\Z=I^-\}.
\end{aligned}
\]
These six events cover $\Om$.

\begin{lemma}\label{lem:robust}
If two triples agree off finitely many faces and diagonals, they have the same $I^+$ and $I^-$. In
particular the six events above are robust.
\end{lemma}

\begin{proof}
Let $S$ be the union of the blocks that contain a changed face or a changed diagonal, a finite set. Let
$C$ be an infinite plus cluster of $G_\ell(\om)$. The set $C\setminus S$ has finitely many components in
$G_\ell(\om)$, each containing a face adjacent to $S$, so one of them, $K$, is infinite. An edge of
$G_\ell(\om)$ between two faces outside $S$ is an edge of $G_\ell(\om')$: for an NN edge the two faces are
unchanged; for a bridge $d$, the block of $d$ contains a face outside $S$, hence no changed face, and $d$
is not a changed diagonal. So $K$ lies in an infinite plus cluster of $G_\ell(\om')$. Under $V_t$ and
translations, $I^\pm$ are shifted by $t$, respectively unchanged.
\end{proof}

\begin{proposition}[One-sided cases]\label{prop:onesided}
$\mub(E_+)=\mub(E_-)=0$.
\end{proposition}

\begin{proof}
On $E_+$ every minus cluster at every level is finite. By Lemmas~\ref{lem:swapid} and~\ref{lem:MM}(i),
for all $\ell$ and $k\ge1$,
\[
\begin{aligned}
\MM\bigl(D(0)=\ell+k,\ |C_\ell(0)|=\infty,\ E_+\bigr)
&=\mub(E_+)-\MM\bigl(D(0)=\ell+k,\ |C_\ell(0)|<\infty,\ E_+\bigr)\\
&=\mub(E_+)-\MM\bigl(D(0)=\ell-k,\ |C_\ell(0)|<\infty,\ E_+\bigr)\\
&=\mub(E_+)-\mub(E_+)=0 .
\end{aligned}
\]
So $\MM$-almost everywhere on $E_+$ the face $0$, and by translation invariance every face, lies in no
infinite plus cluster at any level. This contradicts $I^+=\Z$ unless $\mub(E_+)=0$. The case of $E_-$
is symmetric.
\end{proof}

A height that is determined by the pair up to finite modifications, in the way made precise below, makes
a measure smooth. This is \cite[Lemma~8.4.4]{Sheffield} in our setting.

\begin{lemma}[A canonical lift makes a marginal smooth]\label{lem:canonical}
Let $\varpi$ be a probability measure on a space $\mathcal U$ carrying a measurable action of $\Z^2$ that
preserves $\varpi$. Let $\mu_2$ be an ergodic gradient Gibbs measure, $\mu_1$ a translation-invariant
gradient measure, and $Q_0:=\mu_1\otimes\mu_2\otimes\varpi$. Let $\mathcal E$ be an event with
$Q_0(\mathcal E)>0$ and let $\mathfrak d$ be a measurable map that assigns to each
$(\nabla\psi_1,\nabla\psi_2,u)\in\mathcal E$ a function $\mathfrak d:F\to\Z$ with
$\nabla\mathfrak d=\nabla\psi_2-\nabla\psi_1$, such that
\begin{enumerate}
\item[(a)] $\mathcal E$ is invariant under the diagonal action of $\Z^2$, and
\item[(b)] if $(\nabla\psi_1,\nabla\psi_2,u)\in\mathcal E$ and $\tilde\psi_2\in\Omega$ differs from $\psi_2$ on
finitely many faces, then $(\nabla\psi_1,\nabla\tilde\psi_2,u)\in\mathcal E$ and
$\mathfrak d(\nabla\psi_1,\nabla\tilde\psi_2,u)=\mathfrak d(\nabla\psi_1,\nabla\psi_2,u)+(\tilde\psi_2-\psi_2)$.
\end{enumerate}
Then $\mu_2$ is smooth. The same holds with the roles of the two copies exchanged.
\end{lemma}

\begin{proof}
Let $Q:=Q_0(\cdot\mid\mathcal E)$. Its second marginal has density
$(\mu_1\otimes\varpi)(\text{section of }\mathcal E)/Q_0(\mathcal E)$ with respect to $\mu_2$; by~(a) this
density is translation-invariant, hence constant, so the second marginal is $\mu_2$. Conditionally on
$(\nabla\psi_1,u)$, the law of $\nabla\psi_2$ under $Q$ is $\mu_2$ conditioned on the section of
$\mathcal E$, which by~(b) is invariant under finite modifications; conditioning on such an event
preserves the DLR equations. Let $\psi_1^0$ be the representative of $\nabla\psi_1$ with $\psi_1^0(0)=0$
and $\hat\psi_2:=\psi_1^0+\mathfrak d$, an admissible function with gradient $\nabla\psi_2$. By~(b),
replacing $\psi_2$ by $\tilde\psi_2\sim\gamma_\Lambda(\cdot\mid\psi_2)$ replaces $\hat\psi_2$ by
$\hat\psi_2+(\tilde\psi_2-\psi_2)$, whose conditional law is $\gamma_\Lambda(\cdot\mid\hat\psi_2)$ because the
specification commutes with adding constants. Hence $\E_Q[f(\hat\psi_2)]=\E_Q[\gamma_\Lambda(f\mid\hat\psi_2)]$ for
bounded measurable $f$: the law of $\hat\psi_2$ is a Gibbs measure on heights with gradient law $\mu_2$.
\end{proof}

\begin{proposition}[A top or bottom level]\label{prop:topbot}
Let $\mu_1,\mu_2$ be ergodic. If $\mub(E_{\mathrm{top}}\cup E_{\mathrm{bot}})>0$, then $\mu_1$ and $\mu_2$
are both smooth.
\end{proposition}

\begin{proof}
On $E_{\mathrm{top}}$ let $\mathfrak d:=D-\max I^+$, the lift of $\nabla\psi_2-\nabla\psi_1$ for which
$\max I^+=0$; on $E_{\mathrm{bot}}$ use $\min I^-$ instead. Condition~(a) of Lemma~\ref{lem:canonical}
holds by robustness. For~(b), changing $\psi_2$ on a finite set changes the honest difference $D$ by
$\tilde\psi_2-\psi_2$ and does not change $I^+$ (Lemma~\ref{lem:robust}). Apply
Lemma~\ref{lem:canonical} with $\mathcal U$ the space of $n$ and $\varpi=\pi$, once as stated and once
with the copies exchanged (using $-\mathfrak d$).
\end{proof}

\begin{corollary}\label{cor:cases}
Let $\mu_1\ne\mu_2$ be ergodic translation-invariant gradient Gibbs measures. Then either both are
smooth, or $\mub(E_{\Z\Z})=1$.
\end{corollary}

\begin{proof}
$\mub(E_+\cup E_-)=0$ by Proposition~\ref{prop:onesided}; $\mub(E_\emptyset)=0$ by
Lemma~\ref{lem:exch}, since on $E_\emptyset$ all clusters at all levels are finite; and if
$\mub(E_{\mathrm{top}}\cup E_{\mathrm{bot}})>0$, both measures are smooth by
Proposition~\ref{prop:topbot}.
\end{proof}

\section{The fold, and the proof of Theorem~\ref*{thm:smooth}}\label{sec:fold}

Throughout this section $c>1$, and $\mu_1,\mu_2$ are as in Theorem~\ref{thm:smooth}: ergodic
translation-invariant gradient Gibbs measures of slope $0$; by Lemma~\ref{lem:SFE}(iii) they are equilibrium
states. By
Corollary~\ref{cor:cases} it remains to treat the case
\[
\mub(E_{\Z\Z})=1,
\]
which we assume until the end of Subsection~\ref{subsec:BK}. Fix the band width $M:=2$ (any integer
$M\ge2$ would do; $M\ge2$ is used in Lemma~\ref{lem:band}(iv)). Only $I^-=\Z$ is used in the
construction.

The idea is Sheffield's repeated swap \cite[Section~8.6.3]{Sheffield}. When every level carries infinite
clusters of both signs, no single swap is available, but one can exchange the two copies on infinitely
many bands of levels at once, so that the difference is folded into a strip (Figure~\ref{fig:fold}).
The steps are:
\begin{enumerate}
\item[(1)] a \emph{band index} $k(x)$, defined from the infinite minus clusters at the levels $jM$, which
changes by at most one between neighbouring faces (Lemma~\ref{lem:band});
\item[(2)] the \emph{fold} $R$, which applies to each face the composition of swaps prescribed by its band
index; it is admissible and preserves the joint weight (Lemma~\ref{lem:fold}), and in the image every
infinite cluster at the levels $0$ and $M$ is confined to one \emph{double band}, a pair of adjacent
bands (Lemma~\ref{lem:image});
\item[(3)] a \emph{local reconstruction}: on a box, the image and boundary data of size $O(\text{perimeter})$
determine the original, so the fold does not change the free energy per face
(Lemmas~\ref{lem:reconstruct}--\ref{lem:FEsource});
\item[(4)] hence the image is again an equilibrium state with independent residual energies, and the
Lanford--Ruelle theorem makes it a Gibbs measure (Proposition~\ref{prop:imageFE},
Lemmas~\ref{lem:residual}--\ref{lem:LR}). Sheffield obtains this step from his variational principle
\cite[Lemma~8.3.2 and Theorem~2.5.2]{Sheffield}; the image here carries residual energies and a hard
constraint between the copies, and the subshift formulation handles both;
\item[(5)] a Burton--Keane argument limits the number of infinite clusters of the image
(Lemma~\ref{lem:BK}); then either some double band carries an infinite cluster, and the lowest such
double band gives a canonical height, so that both measures are smooth, or none does, and a symmetry of
the image gives a contradiction.
\end{enumerate}

\subsection{The band index}

For a triple $\om$ with $I^-(\om)=\Z$ and $j\in\Z$, let $T_j(\om)$ be the union of the infinite minus FK
clusters at level $jM$.

\begin{lemma}[The band index]\label{lem:band}\leavevmode
\begin{enumerate}
\item[(i)] $T_j\subset T_{j+1}$; $x\in T_j$ implies $D(x)<jM$; and every face lies in $T_j$ for all large
$j$. Hence $k(x):=\min\{j:x\in T_{j+1}\}$ is a well-defined integer, $x\in T_{k(x)+1}\setminus T_{k(x)}$,
and $D(x)<(k(x)+1)M$.
\item[(ii)] If $x\in T_j$, $y$ is NN-adjacent to $x$ and $D(y)<jM$, then $y\in T_j$.
\item[(iii)] For NN-adjacent faces $|k(x)-k(y)|\le1$, and if $k(y)=k(x)+1=:j$ then $D(x)=jM-1$ and
$D(y)=jM$.
\item[(iv)] For the two faces $x,y$ of a diagonal $d$, $|k(x)-k(y)|\le1$, and if $k(y)=k(x)+1=:j$ then
exactly one of the following holds: ($\alpha$) $D(y)=jM$; ($\beta$) $D(y)=jM+1$, $D(x)=jM-1$ and $D=jM$
on $d^\perp$, so that $d$ is $jM$-monotone; ($\gamma$) $D(x)=D(y)=jM-1$, $D=jM$ on $d^\perp$ and
$n_d\ge1$, so that $d$ is a closed $jM$-saddle of sign $-$.
\item[(v)] $k(V_{2M}\om)=k(\om)+2$, and $k$ is covariant under translations.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $T_j\subset T_{j+1}$ by Lemma~\ref{lem:levels}. Let $C$ be an infinite minus cluster at some level
$j_0M$, $y\in C$, and $y=y_0,\dots,y_m=x$ an NN path. For $jM>\max(j_0M,\max_iD(y_i))$ all $y_i$ are minus
faces at level $jM$, $C$ lies in an infinite minus cluster at level $jM$, and so does $x$.
(ii) An NN edge between two minus faces is an edge of $G_{jM}$.
(iii) Let $k(x)<k(y)$ and $j:=k(x)+1$. Then $x\in T_j$ and $y\notin T_j$, so $D(y)\ge jM$ by~(ii),
$D(x)\le jM-1$, and Lemma~\ref{lem:diff}(i) gives equality in both. Since $x\in T_{j+1}$ and
$D(y)=jM<(j+1)M$, (ii) gives $y\in T_{j+1}$, that is $k(y)=j$.
(iv) Let $z\in d^\perp$. By (iii), $|k(x)-k(y)|\le2$, and if $k(y)=k(x)+2$ then $k(z)=k(x)+1=:j$, and
(iii) for the pairs $\{x,z\}$ and $\{z,y\}$ gives $D(z)=jM$ and $D(z)=(j+1)M-1$, which is impossible
for $M\ge2$. Let $k(y)=k(x)+1=j$; then $x\in T_j$, $y\notin T_j$ and $D(x)\le jM-1$. If $D(y)\ge jM$,
then $D(y)\le D(x)+2$ gives ($\alpha$), or $D(y)=jM+1$ and $D(x)=jM-1$, and then $D=jM$ on $d^\perp$ by
Lemma~\ref{lem:diff}(i), which is ($\beta$). If $D(y)<jM$: if $D(z)<jM$ for some $z\in d^\perp$, then
$z\in T_j$ by (ii) applied to $x$, and $y\in T_j$ by (ii) applied to $z$, a contradiction; so $D=jM$ on
$d^\perp$, $D(x)=D(y)=jM-1$, and the bridge $d$ is closed because $y\notin T_j$, which is ($\gamma$).
(v) is clear.
\end{proof}

\subsection{The folding map}

For $k\in\Z$ let
\[
g_k(p_1,p_2):=\begin{cases}(p_1+kM/2,\ p_2-kM/2)&k\text{ even},\\ (p_2-(k+1)M/2,\ p_1+(k+1)M/2)&k\text{ odd,}\end{cases}
\qquad s_\ell(p_1,p_2):=(p_2-\ell,\ p_1+\ell).
\]
Then $g_j=g_{j-1}\circ s_{jM}$ for every $j$: crossing from band $j-1$ into band $j$ adds one swap at level
$jM$. Define $R(\om):=(\psi_1',\psi_2',n')$ by
\[
(\psi_1',\psi_2')(x):=g_{k(x)}(\psi_1(x),\psi_2(x)),\qquad
n'_d:=n_d+\tfrac12\bigl([\mathsf a(\psi_1';d)+\mathsf a(\psi_2';d)]-[\mathsf a(\psi_1;d)+\mathsf a(\psi_2;d)]\bigr),
\]
and write $D':=\psi_2'-\psi_1'$; thus $D'=D-kM$ where $k$ is even and $D'=(k+1)M-D$ where $k$ is odd.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=0.62cm, y=0.5cm, font=\scriptsize, >={Stealth[length=1.5mm]}]
\fill[black!7] (0,2) rectangle (6.4,4);
\foreach \y/\lab in {0/{0},2/{M},4/{2M}}{
  \draw[dashed, black!50] (0,\y) -- (6.4,\y);
  \node[anchor=east] at (0,\y) {$\lab$};}
\node[anchor=west, black!60] at (6.45,1) {$k$ even};
\node[anchor=west, black!60] at (6.45,3) {$k$ odd};
\node[anchor=west, black!60] at (6.45,5) {$k$ even};
\draw[line width=0.9pt] plot coordinates {(0,0.5) (0.5,1.2) (1,0.9) (1.5,1.7) (1.714,2) (2,2.4) (2.5,2.1) (3,2.9) (3.5,3.6) (4,3.3) (4.389,4) (4.5,4.2) (5,4.8) (5.5,4.4) (6,5.2)};
\draw[->] (0,-0.4) -- (6.6,-0.4) node[below left] {path in $\Z^2$};
\node[anchor=west] at (0.1,5.6) {$D$};
\draw[->, line width=0.8pt] (8.2,1.1) -- (9.8,1.1) node[midway, above] {fold $R$};
\begin{scope}[shift={(10.6,0)}]
\foreach \y/\lab in {0/{0},2/{M}}{
  \draw[dashed, black!50] (0,\y) -- (6.4,\y);
  \node[anchor=east] at (0,\y) {$\lab$};}
\draw[line width=0.9pt] plot coordinates {(0,0.5) (0.5,1.2) (1,0.9) (1.5,1.7) (1.714,2) (2,1.6) (2.5,1.9) (3,1.1) (3.5,0.4) (4,0.7) (4.389,0) (4.5,0.2) (5,0.8) (5.5,0.4) (6,1.2)};
\draw[->] (0,-0.4) -- (6.6,-0.4) node[below left] {path in $\Z^2$};
\node[anchor=west] at (0.1,2.6) {$D'$};
\end{scope}
\end{tikzpicture}
\caption{The fold, schematically. On the left, the difference $D$ along a path, with the bands of
levels $[kM,(k+1)M)$ shaded alternately. The fold shifts the two copies on every band and also exchanges
them on the odd bands, so that $D'=D-kM$ on even bands and $D'=(k+1)M-D$ on odd bands: the difference is folded like an
accordion into a strip of width about $M$ (right). In the proof the band index $k(x)$ of a face is
defined through the infinite minus clusters at the levels $jM$, not through the value of $D$ at $x$
alone, which is what makes the fold admissible and keeps the joint weight unchanged
(Lemmas~\ref{lem:band} and~\ref{lem:fold}).}
\label{fig:fold}
\end{figure}

\begin{lemma}[The fold is admissible and weight-preserving]\label{lem:fold}\leavevmode
\begin{enumerate}
\item[(i)] $R(\om)$ is a triple: $\psi_1',\psi_2'\in\Omega$ and $n'\ge0$. In the notation of
Lemma~\ref{lem:band}(iv), $n'_d=n_d$ if $k$ is constant on $d$ or in case ($\alpha$), $n'_d=n_d+1$ in
case ($\beta$), and $n'_d=n_d-1$ in case ($\gamma$). Moreover $\tau_d(R\om)=\tau_d(\om)$ for every $d$.
\item[(ii)] $R(V_{2M}\om)=R(\om)$ in $\Om$, and $R$ commutes with translations, so $R$ is defined on
$\Om/\langle V_{2M}\rangle$.
\item[(iii)] $\psi_1'+\psi_2'=\psi_1+\psi_2$.
\item[(iv)] $D'\le M-1$ where $k$ is even and $D'\ge1$ where $k$ is odd. For NN-adjacent faces with
$k(y)=k(x)+1=j$, $(D'(x),D'(y))=(1,0)$ if $j$ is even and $(M-1,M)$ if $j$ is odd.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $k(x)=k(y)$, both faces are transformed by the same $g_k$, which shifts each copy by its own
constant and, for odd $k$, exchanges them; NN increments and the $\mathsf a$-sum on a diagonal are preserved.
If $k(y)=k(x)+1=j$, then $(\psi'(x),\psi'(y))=(g_{j-1}\psi(x),g_{j-1}s_{jM}\psi(y))$. For an NN pair,
$D(y)=jM$ by Lemma~\ref{lem:band}(iii), so $s_{jM}$ acts trivially at $y$. For a diagonal, the $\mathsf a$-sum of
the image equals that of the pair in which only $y$ is swapped at level $jM$: in case ($\alpha$) nothing
changes, in case ($\beta$) a $jM$-monotone diagonal becomes a saddle ($+2$), and in case ($\gamma$) a
saddle becomes monotone ($-2$), by Lemma~\ref{lem:diff}(ii); in case ($\gamma$), $n_d\ge1$. (ii)
$g_{k+2}(p_1,p_2+2M)=g_k(p_1,p_2)+(M,M)$. (iii) and (iv) follow from the formulas and
Lemma~\ref{lem:band}(i),(iii).
\end{proof}

\subsection{Structure of the image}

Put $\Pi_m:=\{x:k(x)\in\{2m,2m+1\}\}$ and $\Pi'_m:=\{x:k(x)\in\{2m-1,2m\}\}$, the \emph{double bands}. FK clusters of the image are
those of the triple $R(\om)$, defined with $n'$.

\begin{lemma}[Clusters of the image]\label{lem:image}\leavevmode
\begin{enumerate}
\item[(a)] Every minus FK cluster at level $0$ and every plus FK cluster at level $M$ of $R(\om)$ is
finite.
\item[(b)] Every plus FK cluster at level $0$ of $R(\om)$ is contained in one $\Pi_m$, and every minus FK
cluster at level $M$ of $R(\om)$ is contained in one $\Pi'_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C'$ be a minus cluster at level $0$ of the image. Its faces have $D'<0$, hence even $k$ and
$D<kM$. NN-adjacent faces of $C'$ have the same $k$ (both even, differing by at most $1$), and they are
NN-adjacent minus faces at level $kM$ of $\om$. Let $d=\{x,y\}$ be an open bridge of $C'$: $D'(x)=D'(y)=-1$,
$D'=0$ on $d^\perp$, $n'_d=0$. Then $k(x)=k(y)=:k$ (both even, Lemma~\ref{lem:band}(iv)) and
$D(x)=D(y)=kM-1$. For $z\in d^\perp$, $k(z)\in\{k-1,k,k+1\}$: $k(z)=k+1$ would give $D(z)=(k+2)M$, too
large; $k(z)=k-1$ would give $D(z)=kM$ with $z\in T_k$, impossible; so $k(z)=k$, $D(z)=kM$, $d$ is a
$kM$-saddle of sign $-$ of $\om$, and $n_d=n'_d=0$. So $C'$ is contained in one minus FK cluster at level
$kM$ of $\om$, which is finite because its faces are not in $T_k$. Plus clusters at level $M$ are
treated in the same way with $k$ odd: $D'>M$ if and only if $D<kM$, and a bridge has $D'=M+1$ on $d$ and
$M$ on $d^\perp$, while $k(z)=k\pm1$ would give $D(z)=kM$ with $z\in T_k$, or $D(z)=(k+2)M$.
(b) By Lemma~\ref{lem:fold}(iv), an NN pair in different $\Pi$'s ($k=2m-1$ and $2m$) has $D'=(1,0)$,
so NN edges of the plus graph at level $0$ stay in one $\Pi_m$. Let $d=\{x,y\}$ be a $0$-saddle of sign
$+$ of the image with $k(x)=2m-1$ and $k(y)=2m=:j$. Then $D(x)=jM-1$ and $D(y)=jM+1$, which is case
($\beta$) of Lemma~\ref{lem:band}(iv), and $n'_d=n_d+1\ge1$: the bridge is closed. At level $M$, an NN
pair with $k=2m$ and $2m+1$ has $D'=(M-1,M)$, and a saddle of sign $-$ at level $M$ joining $k(x)=j-1$
(even) and $k(y)=j$ (odd) has $D(x)=jM-1$, $D(y)=jM+1$, case ($\beta$) again.
\end{proof}

\subsection{Local reconstruction}

Let $\Lambda$ be a box, $\partial^*\Lambda$ the set of faces of $\Lambda$ that are $*$-adjacent to its
complement, $b_0$ a fixed corner of $\Lambda$, $\operatorname{diam}$ the NN-diameter of $\Lambda$, and
$L_\Lambda:=M+2+2\operatorname{diam}$. In the following, ``gradients on $\Lambda$'' are the increments
between pairs of faces that both lie in $\Lambda$. For $\om$ with $I^-=\Z$ put
\begin{itemize}
\item $X_\Lambda(\om):=(\nabla\psi_1,\nabla\psi_2$ on $\Lambda$; $D\bmod2M$ on $\Lambda$; $n_d$ for the
diagonals $d\subset\Lambda)$,
\item $Y_\Lambda(\om):=(\nabla\psi_1',\nabla\psi_2'$ on $\Lambda$; $D'\bmod2M$ on $\Lambda$;
$D'^{\mathrm{tr}}:=\max(-1,\min(M+1,D'))$ on $\Lambda$; $n'_d$ for $d\subset\Lambda)$,
\item $B_\Lambda(\om):=\bigl((k(b)-k(b_0))_{b\in\partial^*\Lambda};\ k(b_0)\bmod2;\
\max(-L_\Lambda,\min(L_\Lambda,D'(b_0)))\bigr)$.
\end{itemize}
All three are functions on $\Om/\langle V_{2M}\rangle$. Since $k$ is $1$-Lipschitz along the NN-connected
ring $\partial^*\Lambda$, $B_\Lambda$ takes at most $3^{|\partial^*\Lambda|}\cdot2\cdot(2L_\Lambda+1)$
values.

\begin{lemma}[Reconstruction]\label{lem:reconstruct}
$(X_\Lambda,B_\Lambda)$ and $(Y_\Lambda,B_\Lambda)$ determine each other, and
$\prod_{d\subset\Lambda}q^{\tau_d}$ takes the same value at $X_\Lambda$ and at $Y_\Lambda$.
\end{lemma}

\begin{proof}
The statement about $\tau$ is Lemma~\ref{lem:fold}(i).

\emph{Fact 1.} If $k$ is not constant on $\Lambda$, then $|D'(b_0)|<L_\Lambda$: some NN pair of $\Lambda$ has
different values of $k$, so $D'\in\{0,1,M-1,M\}$ on it (Lemma~\ref{lem:fold}(iv)), and $D'$ is
$1$-Lipschitz along NN steps.

\emph{Fact 2.} $T_j\cap\Lambda$ is the set of faces of $\Lambda$ joined, by a path of minus faces and edges of
$G_{jM}(\om)$ inside $\Lambda$, to a face $b\in\partial^*\Lambda$ with $k(b)<j$. Indeed a face joined to such
a $b$ lies in its infinite cluster; conversely, a path in an infinite cluster from $x\in\Lambda$ to the
complement of $\Lambda$ has a last face in $\Lambda$ before its first exit, and since edges of $G$ join
$*$-adjacent faces, that face is in $\partial^*\Lambda$ and in $T_j$.

\emph{From $(X_\Lambda,B_\Lambda)$ to $Y_\Lambda$.} If the third entry of $B_\Lambda$ is $\pm L_\Lambda$, then
$k\equiv k(b_0)$ on $\Lambda$ by Fact~1; the image on $\Lambda$ is the original ($k(b_0)$ even) or the
original with the copies exchanged ($k(b_0)$ odd), $D'\equiv\pm D\pmod{2M}$, $D'^{\mathrm{tr}}$ is the
constant $-1$ or $M+1$ according to the sign, and $n'=n$. Otherwise $D'(b_0)$ is known; choose the
representative modulo $V_{2M}$ with $k(b_0)\in\{0,1\}$. Then $D(b_0)$, which equals $D'(b_0)+k(b_0)M$ or
$(k(b_0)+1)M-D'(b_0)$, is known, hence the honest $D$ on $\Lambda$, hence all $T_j\cap\Lambda$ by Fact~2,
hence $k$ on $\Lambda$ and $Y_\Lambda$.

\emph{From $(Y_\Lambda,B_\Lambda)$ to $X_\Lambda$.} In the first case invert as above. Otherwise the honest $D'$
on $\Lambda$ is known, and it suffices to recover $k$ on $\Lambda$. For $\kappa\in\Z$ let
$\mathcal T_\kappa:=\{x\in\Lambda:k(x)<\kappa\}$; by Fact~2, $\mathcal T_\kappa=\emptyset$ for
$\kappa\le\min_{\partial^*\Lambda}k$. We claim that $\{x\in\Lambda:k(x)=\kappa\}$ is the set of faces of
$\Lambda\setminus\mathcal T_\kappa$ joined to a \emph{seed} by a path in the graph $\mathfrak G_\kappa$, where
$\mathfrak G_\kappa$ is the plus graph at level $0$ of the image if $\kappa$ is odd, and the minus graph at
level $M$ of the image if $\kappa$ is even, restricted to the faces of $\Lambda\setminus\mathcal T_\kappa$ and
to bridges $d\subset\Lambda\setminus\mathcal T_\kappa$; the seeds are the faces $b\in\partial^*\Lambda$ with
$k(b)=\kappa$ and the faces of $\Lambda\setminus\mathcal T_\kappa$ that are NN-adjacent to $\mathcal T_\kappa$.
This determines $\mathcal T_{\kappa+1}$ from $\mathcal T_\kappa$, the image and $B_\Lambda$, hence $k$ on
$\Lambda$ by induction on $\kappa$.

We prove the claim for odd $\kappa$; the even case is the same with level $M$. Put $j:=\kappa+1$.
(1) Faces with $k=\kappa$ are plus faces at level $0$ of the image ($D'\ge1$). For two such faces, an NN
edge is an edge of both $G_{jM}(\om)$ (both have $D<jM$) and $\mathfrak G_\kappa$. A bridge of $G_{jM}(\om)$
between them ($D=jM-1$ on $d$, $jM$ on $d^\perp$, $n_d=0$) has $k=j$ on $d^\perp$, because faces with
$D=jM$ are not in $T_j$ and are NN-adjacent to faces with $k=\kappa$; so $D'=1$ on $d$, $D'=0$ on
$d^\perp$ and $n'_d=n_d=0$, a bridge of $\mathfrak G_\kappa$. Conversely, a bridge of $\mathfrak G_\kappa$
between two faces with $k=\kappa$ has $D=jM-1$ on $d$, and for $z\in d^\perp$, where $D'(z)=0$: $k(z)=\kappa$
is impossible (odd band, $D'\ge1$), $k(z)=\kappa-1$ would give $D(z)=(\kappa-1)M$, too small for $M\ge2$,
so $k(z)=j$ and $D(z)=jM$, a bridge of $G_{jM}(\om)$.
(2) Seeds have $k=\kappa$: a face of $\Lambda\setminus\mathcal T_\kappa$ has $k\ge\kappa$, and if it is
NN-adjacent to a face with $k<\kappa$, then $k=\kappa$.
(3) No edge of $\mathfrak G_\kappa$ joins a face with $k=\kappa$ to one with $k=\kappa+1$
(Lemma~\ref{lem:image}(b); its proof is local). Hence every face joined to a seed in $\mathfrak G_\kappa$
has $k=\kappa$.
(4) Conversely, let $k(x)=\kappa$ with $x\in\Lambda$. Then $x$ lies in an infinite minus cluster of
$G_{jM}(\om)$. Follow a path in it from $x$ until it is about to leave $\Lambda$ or to enter
$\mathcal T_\kappa$. Up to that point its faces are in $T_j\setminus\mathcal T_\kappa$, that is, have
$k=\kappa$, and its edges are edges of $\mathfrak G_\kappa$ by~(1). If the next step leaves $\Lambda$, the
current face is a seed of the first kind. If the next step enters $\mathcal T_\kappa$, it is an NN step
(a bridge at level $jM$ has $D=jM-1$ on both faces, while faces with $k<\kappa$ have
$D<\kappa M\le jM-2$), so the current face is a seed of the second kind.
\end{proof}

\subsection{Free energy of the image}

We now compare free energies per face. The original pair, seen through the pattern $X_\Lambda$, has the
free energy of two independent equilibrium states (Lemma~\ref{lem:FEsource}(i)); by Lemma~\ref{lem:reconstruct}
the image, seen through $Y_\Lambda$, has at most that much plus the entropy of the boundary data
$B_\Lambda$, which is of the order of the perimeter (Lemma~\ref{lem:FEcompare}). Since no pair process can
do better than two equilibrium states (Lemma~\ref{lem:FEsource}(ii)), the image is itself optimal, and this
forces its residual energies to be independent and geometric (Lemma~\ref{lem:residual}) and its pair
marginal to be a Gibbs measure (Lemma~\ref{lem:LR}).

Let $\Psh$ be the law on $\Om/\langle V_{2M}\rangle$ of the class of $\om^{(\vartheta)}$, where the gradient
triple has law $\mub$ and $\vartheta$ is uniform on $\{0,\dots,2M-1\}$ and independent. Then $\Psh$ is
translation-invariant and $\Psh(I^-=\Z)=1$. Let
\[
\rhob:=\Psh\circ R^{-1},
\]
a translation-invariant probability measure on $\Om$ (Lemma~\ref{lem:fold}(ii)).

For a box $\Lambda$ put $W_\Lambda:=\prod_{d\subset\Lambda}q^{\tau_d}=\prod_{d\subset\Lambda}c^{\mathsf a(\psi_1;d)+\mathsf a(\psi_2;d)}q^{n_d}$,
$N_\Lambda:=\#\{d\subset\Lambda\}$, and for the law $p$ of a pattern $Z_\Lambda$ ($Z=X$ or $Y$) put
$\mathrm{FE}(Z_\Lambda):=\sum_zp(z)\log(p(z)/W_\Lambda(z))$. For a translation-invariant law $Q$ of a pair
process (a gradient pair, possibly with decorations) put
\[
P^{(2)}(Q):=\mathsf h(Q)+\log c\cdot Q\Bigl(\sum_{d\in\{d^+_0,d^-_0\}}\bigl[\mathsf a(\psi_1;d)+\mathsf a(\psi_2;d)\bigr]\Bigr).
\]

\begin{lemma}[The fold costs no free energy]\label{lem:FEcompare}
$\mathrm{FE}(Y_\Lambda\text{ under }\Psh)\le\mathrm{FE}(X_\Lambda\text{ under }\Psh)
+\log\bigl(3^{|\partial^*\Lambda|}\cdot2\cdot(2L_\Lambda+1)\bigr)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:reconstruct}, $(X_\Lambda,B_\Lambda)\mapsto(Y_\Lambda,B_\Lambda)$ is a bijection between the
supports that preserves $W_\Lambda$. So $\sum p(x,b)\log(p(x,b)/W_\Lambda(x))=\sum p'(y,b)\log(p'(y,b)/W_\Lambda(y))=:J$.
Now $\mathrm{FE}(X_\Lambda)=J+H(B_\Lambda\mid X_\Lambda)$ and $\mathrm{FE}(Y_\Lambda)=J+H(B_\Lambda\mid Y_\Lambda)$,
with $H$ the conditional Shannon entropy, and $0\le H\le\log\#\{\text{values of }B_\Lambda\}$.
\end{proof}

\begin{lemma}[Free energy of the original pair]\label{lem:FEsource}\leavevmode
\begin{enumerate}
\item[(i)] $\lim_\Lambda|\Lambda|^{-1}\mathrm{FE}(X_\Lambda\text{ under }\Psh)=-(2P^*+2\log c)+2\log(1-q)$.
\item[(ii)] For every translation-invariant law $Q$ of a pair process on admissible pairs, with
decorations each of which takes, on a box $\Lambda$, at most $e^{o(|\Lambda|)}$ values given the gradient
pair on $\Lambda$: $P^{(2)}(Q)\le2P^*+2\log c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Under $\Psh$ the pattern $X_\Lambda$ consists of independent pieces with laws $\mu_1|_\Lambda$,
$\mu_2|_\Lambda$, the uniform law on $\Z/2M$ (the value of $D\bmod2M$ at one face), and $\pi$ on the
diagonals. So $\mathrm{FE}(X_\Lambda)=-H(\mu_1|_\Lambda)-H(\mu_2|_\Lambda)-\log2M-\log c\sum_{d\subset\Lambda}
(\mu_1(\mathsf a_d)+\mu_2(\mathsf a_d))+N_\Lambda\log(1-q)$. Divide by $|\Lambda|$: $N_\Lambda/|\Lambda|\to2$, and
$\mathsf h(\mu_i)+\log c\cdot\mu_i(\mathsf a(d^+_0)+\mathsf a(d^-_0))=P(\mu_i)+\log c=P^*+\log c$ because $\mu_i$ is an
equilibrium state.
(ii) The Shannon entropy of the decorated pattern on $\Lambda$ is at most that of the two gradient
patterns plus $o(|\Lambda|)$, so $\mathsf h(Q)\le\mathsf h(Q^1)+\mathsf h(Q^2)$ for the two gradient
marginals, and $P(Q^i)\le P^*$.
\end{proof}

The decorations used below are $D'\bmod2M$ and $D'^{\mathrm{tr}}$. On a box $\Lambda$, given the gradient
pair on $\Lambda$, the first is determined by its value at one face, and the second by
$\max(-1-\operatorname{diam},\min(M+1+\operatorname{diam},D'(x_0)))$ for a face $x_0\in\Lambda$; so they take
at most $2M(2M+4+2\operatorname{diam})$ values, which is $e^{o(|\Lambda|)}$.

\begin{proposition}[The image is an equilibrium state]\label{prop:imageFE}
Let $Y^{\mathrm{pr}}$ be the pair part of $Y$ (the gradients of $\psi_1',\psi_2'$, $D'\bmod2M$ and
$D'^{\mathrm{tr}}$) and $\rho^{\mathrm{pr}}$ its law under $\rhob$. Then
\begin{enumerate}
\item[(i)] $P^{(2)}(\rho^{\mathrm{pr}})=2P^*+2\log c$;
\item[(ii)] $\lim_\Lambda|\Lambda|^{-1}\mathcal H\bigl(\operatorname{law}Y_\Lambda\,\big\|\,\operatorname{law}Y^{\mathrm{pr}}_\Lambda\otimes\pi_\Lambda\bigr)=0$,
where $\mathcal H(\cdot\,\|\,\cdot)$ is relative entropy and $\pi_\Lambda$ the product of $\pi_0$ over the diagonals in
$\Lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $W_\Lambda(y,n)=c^{\sum\mathsf a}\prod q^{n_d}$ and $\pi_\Lambda(n)=(1-q)^{N_\Lambda}\prod q^{n_d}$, the chain rule
gives
\[
\mathrm{FE}(Y_\Lambda)=\Bigl[-H(Y^{\mathrm{pr}}_\Lambda)-\log c\sum_{d\subset\Lambda}\rhob\bigl(\mathsf a(\psi_1';d)+\mathsf a(\psi_2';d)\bigr)\Bigr]
+\mathcal H\bigl(\operatorname{law}Y_\Lambda\,\big\|\,\operatorname{law}Y^{\mathrm{pr}}_\Lambda\otimes\pi_\Lambda\bigr)+N_\Lambda\log(1-q).
\]
The bracket divided by $|\Lambda|$ tends to $-P^{(2)}(\rho^{\mathrm{pr}})$, and the relative entropy is
nonnegative. By Lemmas~\ref{lem:FEcompare} and~\ref{lem:FEsource}(i),
$-P^{(2)}(\rho^{\mathrm{pr}})+\limsup|\Lambda|^{-1}\mathcal H(\cdots)\le-(2P^*+2\log c)$, and by
Lemma~\ref{lem:FEsource}(ii), $P^{(2)}(\rho^{\mathrm{pr}})\le2P^*+2\log c$. Both claims follow.
\end{proof}

\begin{lemma}[Residual energies of the image]\label{lem:residual}
Under $\rhob$, $n'$ is independent and identically distributed with law $\pi_0$ and independent of the pair
$(\psi_1',\psi_2')\in\Om$.
\end{lemma}

\begin{proof}
Fix a box $\Lambda_0$ and let $H_0:=\mathcal H(\operatorname{law}Y_{\Lambda_0}\,\|\,\operatorname{law}Y^{\mathrm{pr}}_{\Lambda_0}\otimes\pi_{\Lambda_0})$.
For a large box $\Lambda$ containing $m$ disjoint translates $\Lambda^{(1)},\dots,\Lambda^{(m)}$ of $\Lambda_0$, with
$n^{(i)}$ the restriction of $n'$ to the diagonals in $\Lambda^{(i)}$,
\[
\begin{aligned}
\mathcal H(\operatorname{law}Y_\Lambda\,\|\,\operatorname{law}Y^{\mathrm{pr}}_\Lambda\otimes\pi_\Lambda)
&\ge\sum_i\E\Bigl[\mathcal H\bigl(\operatorname{law}(n^{(i)}\mid Y^{\mathrm{pr}}_\Lambda,n^{(1)},\dots,n^{(i-1)})\,\big\|\,\pi\bigr)\Bigr]\\
&\ge\sum_i\E\Bigl[\mathcal H\bigl(\operatorname{law}(n^{(i)}\mid Y^{\mathrm{pr}}_{\Lambda^{(i)}})\,\big\|\,\pi\bigr)\Bigr]=mH_0,
\end{aligned}
\]
by monotonicity of relative entropy under marginalisation, the chain rule, convexity (conditioning on
less decreases the expected relative entropy) and translation invariance. Taking $m|\Lambda_0|/|\Lambda|\to1$
and using Proposition~\ref{prop:imageFE}(ii) gives $H_0=0$. So for every box $\Lambda_0$, $n'$ on the
diagonals of $\Lambda_0$ has law $\pi$ and is independent of $Y^{\mathrm{pr}}_{\Lambda_0}$; applying this to boxes
$\Lambda_1\supset\Lambda_0$ and letting $\Lambda_1\uparrow F$, $n'$ on $\Lambda_0$ is independent of the whole
process $Y^{\mathrm{pr}}$. Finally the pair $(\psi_1',\psi_2')\in\Om$ is a measurable function of
$Y^{\mathrm{pr}}$: the honest $D'$ is determined by the gradients and by $D'^{\mathrm{tr}}$ at any face where
$0\le D'\le M$, and such faces exist because $k$ is not constant (Lemma~\ref{lem:fold}(iv)).
\end{proof}

\begin{lemma}[Equilibrium implies Gibbs]\label{lem:LR}
The pair marginal of $\rhob$ satisfies the DLR equations with honest difference: for every finite
$A\subset F$ and every bounded measurable function $f$ of pairs $(\psi_1',\psi_2')$ modulo common shifts,
$\rhob(f)=\rhob((\gamma_A\otimes\gamma_A)f)$.
\end{lemma}

\begin{proof}
Fix an integer $N\ge3$. Let $\mathbb Y_N\subset((\Z/N)^2)^F$ be the set of pairs $(y_1,y_2)$ with
$y_i(x+e_j)-y_i(x)\in\{0,1\}\bmod N$ for all $x,i,j$; it is a nearest-neighbour subshift of finite type,
hence has the topological Markov property \cite[p.~11]{BGMT}. Every element of $\mathbb Y_N$ is the
reduction mod $N$ of a pair of admissible functions, unique up to adding multiples of $N$ to each: the
four increments around a block lie in $\{0,1\}$ and sum to $0\bmod N$, hence to $0$, so the increments
integrate on $\Z^2$. Let $\Phi$ be the interaction with
$\Phi_{B(x)}(y):=-\log w_x(y_1)-\log w_x(y_2)$ and $\Phi_A:=0$ for every other $A$; it is bounded, of
finite range and translation-invariant, hence absolutely summable.

Let $\rho_N$ be the law of $((\psi_1'+U)\bmod N,(\psi_2'+U)\bmod N)$, with $(\psi_1',\psi_2')$ a
representative of the pair under $\rhob$ and $U$ uniform on $\Z/N$ and independent. It is
translation-invariant and its entropy is $\mathsf h(\rho^{\mathrm{pr}})$, since both processes are the
gradient pair with decorations of subexponential complexity. By Proposition~\ref{prop:imageFE}(i),
$\mathsf h(\rho_N)-\rho_N(f_\Phi)=P^{(2)}(\rho^{\mathrm{pr}})-2\log c=2P^*$, and by
Lemma~\ref{lem:FEsource}(ii) no invariant measure on $\mathbb Y_N$ does better, so $\rho_N$ is an
equilibrium measure for $f_\Phi$. By the Lanford--Ruelle theorem for subshifts of finite type
(Theorem~\ref{thm:BGMT}), $\rho_N$ is a Gibbs measure for $\Phi$: for every finite $A$, the conditional law of
the pattern on $A$ given the pattern off $A$ is the Boltzmann distribution on the patterns $u$ with
$u\vee y_{A^c}\in\mathbb Y_N$.

Let $A$ be a box. Its complement is connected, so the patterns $u$ with $u\vee y_{A^c}\in\mathbb Y_N$
correspond, by the lifting property applied to the whole configuration, to the admissible fillings of
$A$ for each copy, and the Boltzmann weights are those of $\gamma_A\otimes\gamma_A$. Hence
$\rhob(f)=\rhob((\gamma_A\otimes\gamma_A)f)$ for every $f$ that is a bounded function of the gradient pair on
a finite window and of $D'(x_0)\bmod N$. For a bounded $f$ of the gradient pair on a window and of the
honest $D'(x_0)$, let $f_N$ be the same function evaluated at the representative of $D'(x_0)\bmod N$ in
$(-N/2,N/2]$; then $f_N\to f$ and $(\gamma_A\otimes\gamma_A)f_N\to(\gamma_A\otimes\gamma_A)f$ pointwise and
boundedly as $N\to\infty$, since the kernel changes $D'(x_0)$ by at most $|A|$. Such $f$ generate the
$\sigma$-field, which proves the claim for boxes. For a general finite $A$ choose a box $B\supset A$; by
consistency of the specification, $(\gamma_B\otimes\gamma_B)(\gamma_A\otimes\gamma_A)=\gamma_B\otimes\gamma_B$, so
$\rhob(\gamma_A\otimes\gamma_A)=\rhob(\gamma_B\otimes\gamma_B)(\gamma_A\otimes\gamma_A)=\rhob(\gamma_B\otimes\gamma_B)=\rhob$.
\end{proof}

For a finite $A$ whose complement is not connected the correspondence used for boxes fails: the
mod-$N$ kernel allows the heights inside a hole to shift by a multiple of $N$. This is why boxes are
treated first.

\begin{proposition}[The image is a Gibbs measure]\label{prop:imageGibbs}
$\rhob$ is a translation-invariant probability measure on $\Om$ with $\rhob\gb_\Lambda=\rhob$ for every finite
$\Lambda$.
\end{proposition}

\begin{proof}
Lemmas~\ref{lem:residual} and~\ref{lem:LR}.
\end{proof}

\subsection{Burton--Keane, and the proof of Theorem~\ref*{thm:smooth}}\label{subsec:BK}

Statements about ``the image'' concern $R(\om)$ with $\om$ distributed according to $\Psh$. Its law $\rhob$
satisfies Proposition~\ref{prop:imageGibbs}, so Lemmas~\ref{lem:finiteswap} and~\ref{lem:MM}--\ref{lem:exch}
apply to $\rhob$ directly; no lift is needed, since $\rhob$ is a probability measure on triples with honest
difference.

\begin{lemma}[Sublinear growth along the axes]\label{lem:sublinear}
$\Psh$-almost surely, for $i=1,2$ and both signs, $h_1(\pm me_i)/m\to0$, $h_2(\pm me_i)/m\to0$ and
$D'(\pm me_i)/m\to0$ as $m\to\infty$, where $h_i:=2\psi_i-x_1-x_2$ is normalised by $h_i(0)=0$.
Consequently $h_1':=2\psi_1'-x_1-x_2=(h_1+h_2)/2-D'$ and $h_2':=(h_1+h_2)/2+D'$ satisfy the same.
\end{lemma}

\begin{proof}
For $\mu_i$: $\xi:=h(e_1)-h(0)$ is bounded, and by Birkhoff's theorem $(h(me_1)-h(0))/m$ converges almost
surely to $f:=\E[\xi\mid\text{invariant }\sigma\text{-field of the shift by }e_1]$. Since
$|h(me_1+e_2)-h(me_1)|\le1$, $f$ is also invariant under the shift by $e_2$, hence constant by
ergodicity, and equal to the slope $0$. For $D'$: it is an integer field with translation-invariant law
and NN increments bounded by $1$; Birkhoff's theorem gives almost sure convergence of $D'(me_1)/m$, and
the limit is $0$ because $D'(me_1)$ has the law of $D'(0)$. The formulas for $h_i'$ follow from
Lemma~\ref{lem:fold}(iii).
\end{proof}

\begin{lemma}[Finitely many infinite clusters]\label{lem:BK}
$\rhob$-almost surely the plus graph at level $0$ has finitely many infinite clusters, and so has the
minus graph at level $M$.
\end{lemma}

\begin{proof}
We treat the plus graph $\mathfrak G$ at level $0$; the other case is symmetric (exchange the copies and
shift by $M$). Suppose that with positive probability there are infinitely many infinite clusters, and
choose $r$ such that with positive probability $\Lambda_r:=[-r,r]^2$ meets at least three of them.

\emph{Modification.} Let $A_0$ be the smallest even integer at least $\max_{\Lambda_r}h_1'+2r+2$, let
$G(x):=A_0-|x_1|-|x_2|$, an admissible height in $h$-coordinates, and $S_G:=\{x:G(x)\ge h_1'(x)+2\}$; then
$\Lambda_r\subset S_G$. By Lemma~\ref{lem:sublinear} the set $\{x:h_2'(x)+|x|_1<A_0\}$ is finite almost
surely: if $h_2'(x)-h_2'(0)\le-|x|_1+t$, then comparing along $0\to(x_1,0)\to x$ and $0\to(0,x_2)\to x$ and
using $|h_2'(y)-h_2'(y')|\le|y-y'|_1$ gives $h_2'(x_1,0)-h_2'(0)\le-|x_1|+t$ and
$h_2'(0,x_2)-h_2'(0)\le-|x_2|+t$, which by Lemma~\ref{lem:sublinear} bounds $|x_1|$ and $|x_2|$. So we can fix
$n$ such that with positive probability $\Lambda_r$ meets at least three infinite clusters and $G\le h_2'$
off $\Lambda_n$; call this event $\mathcal A$. On $\mathcal A$ define the modified triple $m(\om')$ by
replacing $h_2'$ with $h_2'':=h_2'\vee(G\wedge(h_1'+2))$ and keeping $\psi_1'$ and $n'$. By
Lemma~\ref{lem:lattice} it is admissible. It differs from $\om'$ only on faces of $\Lambda_n$; its
difference $D''=\max(D',\min((G-h_1')/2,1))\ge D'$; $D''\ge1$ on $S_G\cap\Lambda_n$; and faces with
$D''\ge1>D'$ lie in $S_G\cap\Lambda_n$. Since $\gb_{\Lambda_n}(\{m(\om')\}\mid\om')>0$ and $\rhob\gb_{\Lambda_n}=\rhob$,
we have $\rhob(\mathcal T)\ge\int_{\mathcal A}\gb_{\Lambda_n}(\{m(\om')\}\mid\om')\,\rhob(\dd\om')>0$ for every event
$\mathcal T$ that contains all $m(\om')$ with $\om'\in\mathcal A$.

\emph{Trifurcation.} Let $\mathcal T$ be the event that there is a finite connected set $\hat Q$ of
vertices of $\mathfrak G$, contained in $\Lambda_n$, such that $\mathfrak G\setminus\hat Q$ has at least three
infinite components adjacent to $\hat Q$. We claim that $m(\om')\in\mathcal T$ for $\om'\in\mathcal A$. Write
$\mathfrak G'$ and $\mathfrak G''$ for the graphs of $\om'$ and $m(\om')$. The set $S_G\cap\Lambda_n$ is
NN-connected, since $G-h_1'$ does not decrease along an NN step that decreases $|x|_1$, so every monotone
path to the origin stays in $S_G$; and it consists of plus faces of $\mathfrak G''$. Let $\hat Q$ be the
component of $\mathfrak G''$ restricted to $\Lambda_n$ that contains it.
(1) Every vertex of $\mathfrak G''$ outside $\hat Q$ is a plus face of $\om'$ with $D''=D'$, and every edge
of $\mathfrak G''$ between two such vertices is an edge of $\mathfrak G'$: for an NN edge this is clear; for a
bridge $d$, $D''=1$ on $d$ and $D''=0$ on $d^\perp$ force $D'=1$ on $d$ and then $D'=0$ on $d^\perp$ (since
$D'\le D''$ and by Lemma~\ref{lem:diff}(i)), and $n'$ is unchanged. Hence every component of
$\mathfrak G''\setminus\hat Q$ is contained in one cluster of $\mathfrak G'$.
(2) If $C$ is an infinite cluster of $\mathfrak G'$ meeting $\Lambda_r$, then $C\cup\hat Q$ is connected in
$\mathfrak G''$: faces of $C$ stay plus faces, NN edges stay, and for a bridge $d$ of $C$ either $D''=0$
on $d^\perp$ and it stays an open bridge, or some $z\in d^\perp$ has $D''(z)\ge1$ and the two faces of $d$
are joined through $z$. Removing the finite set $\hat Q$ from the connected, infinite, locally finite
graph on $C\cup\hat Q$ leaves finitely many components, one of which is infinite, adjacent to $\hat Q$, and
contained in $C$. Three clusters $C$ give three distinct such components by~(1).

\emph{Counting.} By translation invariance each translate $\Lambda_n+(2n+1)z$ carries the translated event
with probability $\delta:=\rhob(\mathcal T)>0$, so the expected number of such tiles inside $\Lambda_N$ grows like
$\delta N^2/(2n+1)^2$. The sets $\hat Q$ of distinct tiles are disjoint and connected, and each other $\hat Q$
lies in one component of $\mathfrak G\setminus\hat Q$; so after contracting all of them to points, each point
still separates at least three infinite components. The counting argument of Burton and
Keane~\cite{BurtonKeane} (count the leaves of the resulting forest on the boundary) bounds their number by
the number $O(N)$ of faces $*$-adjacent to $\Lambda_N$, since bridges join diagonal faces. This is a contradiction for large $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
Let $\mu_1\ne\mu_2$ be as in the theorem. By Corollary~\ref{cor:cases} either both are smooth or
$\mub(E_{\Z\Z})=1$; assume the latter. Let $\mathcal M$ be the set of $m\in\Z$ such that $\Pi_m$ contains an
infinite plus FK cluster at level $0$ of the image, and $\mathcal M'$ the set of $m$ such that $\Pi'_m$
contains an infinite minus FK cluster at level $M$ of the image, both computed for a representative of
$\om$ modulo $V_{2M}$, which shifts them by $1$. By Lemmas~\ref{lem:image}(b) and~\ref{lem:BK},
$\mathcal M$ and $\mathcal M'$ are finite almost surely.

\emph{Case 1: $\Psh(\mathcal M\ne\emptyset)>0$ or $\Psh(\mathcal M'\ne\emptyset)>0$.} Say the first. A gradient
triple $(\nabla\psi_1,\nabla\psi_2,n)$ has $2M$ classes of honest lifts modulo $V_{2M}$, of which $\Psh$
picks one uniformly. Let $\mathcal E_0$ be the event, of the gradient triple, that $\mathcal M$ is finite
for every one of the $2M$ classes and nonempty for at least one; $\mub(\mathcal E_0)>0$. On $\mathcal E_0$,
each class with $\mathcal M\ne\emptyset$ has exactly one honest lift $D$ for which $\min\mathcal M=0$; let
$\mathfrak d$ be the smallest of these at most $2M$ lifts, which differ by constants. We apply
Lemma~\ref{lem:canonical} with $\mathcal U$ the space of $n$, $\varpi=\pi$ and $\mathcal E=\mathcal E_0$.
Condition~(a) holds since $\mathcal E_0$ is translation-invariant. For~(b), let $\tilde\psi_2$ differ from
$\psi_2$ on a finite set and fix an honest lift $D$; the lift $\tilde D:=D+(\tilde\psi_2-\psi_2)$ of the new
triple still has $I^-=\Z$ (Lemma~\ref{lem:robust}). Let $S$ be a box containing all blocks that meet the
changed set, and $S^+$ its $*$-neighbourhood.
\begin{enumerate}
\item[(1)] If $jM$ exceeds $D$ and $\tilde D$ on $S^+$, the minus graphs at level $jM$ of the two triples
coincide: all faces of $S^+$ are minus faces for both, and a $jM$-saddle cannot meet $S$, since it would
lie in $S^+$ and contain faces with $D=jM$; so the bridges are the same.
\item[(2)] If $jM$ is at most $D$ and $\tilde D$ on $S^+$, there is no minus face at level $jM$ in $S^+$ for
either triple, no $jM$-saddle of sign $-$ meets $S$, and again the minus graphs coincide.
In both cases $T_j$ is unchanged.
\item[(3)] For the finitely many remaining $j$, $T_j$ changes by finitely
many faces: a face of the old $T_j$ is in the new one unless it lies in $S$ or in a finite component of
its old cluster minus $S$, and symmetrically, as in Lemma~\ref{lem:robust}.
\end{enumerate}
So $k$, and hence $R(\om)$, changes on finitely many faces and diagonals only. As in the proof of
Lemma~\ref{lem:robust}, an infinite plus cluster at level $0$ of the old image contains an infinite
connected piece that is unchanged, is contained in a cluster of the new image, and lies in the same
$\Pi_m$, since old and new $k$ agree there and the new cluster lies in one $\Pi_m$ by
Lemma~\ref{lem:image}(b); and symmetrically. So $\mathcal M$, computed in the lifts $D$ and $\tilde D$, is
the same set, the canonical lifts of corresponding classes differ by $\tilde\psi_2-\psi_2$, and so do their
minima: $\mathfrak d$ changes by $\tilde\psi_2-\psi_2$. The same argument applies to finite changes of
$\psi_1$, for which $\mathfrak d$ changes by $-(\tilde\psi_1-\psi_1)$. Lemma~\ref{lem:canonical}, in both
versions, shows that $\mu_1$ and $\mu_2$ are smooth.

\emph{Case 2: $\mathcal M=\emptyset=\mathcal M'$ almost surely.} Then, with Lemma~\ref{lem:image}(a),
$\rhob$-almost surely the image has no infinite FK cluster at level $0$ and none at level $M$. By
Proposition~\ref{prop:imageGibbs} and the proof of Lemma~\ref{lem:exch} applied to the probability
measure $\rhob$ at level $0$, $\rhob$ is invariant under the exchange $(\psi_1',\psi_2',n')\mapsto(\psi_2',\psi_1',n')$,
so $D'(0)$ and $-D'(0)$ have the same law. The same argument at level $M$ (swap all clusters at level
$M$ contained in $\Lambda_N$; in the limit $(\psi_1',\psi_2')\mapsto(\psi_2'-M,\psi_1'+M)$) shows that $D'(0)$
and $2M-D'(0)$ have the same law. Hence $D'(0)$ and $D'(0)+2M$ have the same law, which is impossible
for an integer-valued random variable. So Case~2 does not occur.
\end{proof}

\section{The plane measure: proof of Theorem~\ref*{thm:plane}}\label{sec:plane}

Throughout this section $1\le c\le2$. The plane measure is a gradient Gibbs measure of slope $0$ by
\cite{DKLM} (Subsection~\ref{subsec:planeGibbs}). Its spin representation provides nested open circuits
around every face, with a Markov property across each circuit (Subsection~\ref{subsec:circuits}); these give
tail triviality (Subsection~\ref{subsec:tail}) and roughness (Subsection~\ref{subsec:rough},
Figure~\ref{fig:circuits}).

\emph{Notation.} We use the notation of \cite[Section~14]{DKLM}. The faces split
into even faces $F^\circ$, forming a square lattice with the diagonal adjacency $E^\circ$, and odd faces
$F^\bullet$. For a height function $h$, the spins are $\sigma^\circ(u)=+$ if and only if $h(u)\in4\Z$ for
$u$ even, and $\sigma^\bullet(v)=+$ if and only if $h(v)\in1+4\Z$ for $v$ odd; for NN-adjacent faces $u$
even and $v$ odd, $h(v)-h(u)=\sigma^\circ(u)\sigma^\bullet(v)$ \cite[(247)]{DKLM}. An \emph{even domain} $\mathcal V$
is bounded by a self-avoiding circuit $\partial\mathcal V$ of $E^\circ$. For an even domain $\mathcal V$ and
$\#\in\{+,-\}$, $\mu^\#_{\mathcal V}$ is the measure of \cite[Definition~14.5]{DKLM} on triples
$(\sigma^\circ,\omega,\sigma^\bullet)$, with $\omega\subset E^\circ(\mathcal V)$ a set of open edges. Under $\mu^+_{\mathcal V}$ the
height function with $h=0$ on $\partial\mathcal V$ has law proportional to $\ind{h|_{\partial\mathcal V}\equiv0}\,c^{\#A(h)}$
\cite[(248)]{DKLM}, where $A(h)$ is the set of diagonals of $\mathcal V$ on which $h$ is constant; this is the
six-vertex measure on $\mathcal V$ with that boundary condition, up to the blocks that straddle $\partial\mathcal V$,
which contribute a constant. Let $\mu_{\Z^2}$ be the full-plane measure of \cite[Theorem~17.1]{DKLM}: the
common limit of $\mu^+_{\mathcal V}$ and $\mu^-_{\mathcal V}$ as $\mathcal V\uparrow\Z^2$ \cite[(306)]{DKLM}.

\subsection{The plane measure is a gradient Gibbs measure of slope zero}\label{subsec:planeGibbs}

\begin{lemma}[Gibbs property, invariance, slope]\label{lem:planeGibbs}\leavevmode
\begin{enumerate}
\item[(a)] The gradient law of $h$ under $\mu_{\Z^2}$ is $\Pp_c$, and it is a gradient Gibbs measure of the
six-vertex model.
\item[(b)] $\Pp_c$ is invariant under the translations of $\Z^2$ and has slope $0$.
\item[(c)] Under $\mu^+_{\mathcal V}$, conditionally on the spins, the edges $xy\in E^\circ(\mathcal V)\setminus\partial\mathcal V$ are
independent, with $\omega(xy)=0$ if $\sigma^\circ(x)\ne\sigma^\circ(y)$, $\omega(xy)=1$ if
$\sigma^\circ(x)=\sigma^\circ(y)$ and $\sigma^\bullet$ disagrees across $xy$, and $\omega(xy)$ Bernoulli$(1/c)$ if
both agree. This rule depends on the spins only through $\nabla h$, and it holds under $\mu_{\Z^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cite[(248)]{DKLM}, for a finite set $\Lambda$ of faces and an even domain $\mathcal V$ such that every block
meeting $\Lambda$ consists of faces of $\mathcal V$ not on $\partial\mathcal V$, the conditional law under $\mu^+_{\mathcal V}$ of $h$ on
$\Lambda$ given $h$ off $\Lambda$ is $\gamma_\Lambda$. Both sides of the DLR equation for a local test function
are local, so the equation passes to the limit $\mathcal V\uparrow\Z^2$. By \cite[Lemma~18.7(iii)]{DKLM} the gradient
law of $h$ under $\mu_{\Z^2}$ is $\Pp_{\Z^2}=\Pp_c$.
(b) Invariance is part of \cite[Theorem~2.2]{DKLM}. The measure $\mu^+_{\mathcal V}$ is invariant under $h\mapsto-h$
by (248), so the limit is, and $\mu_{\Z^2}[h(x+e_i)-h(x)]=0$.
(c) This is \cite[(238)--(240)]{DKLM}. The agreement pattern is $A(h)$, a function of $\nabla h$; the rule
is local and passes to the limit. At $c=1$ the last case is deterministic.
\end{proof}

By (c), the pair $(\nabla h,\omega)$ can be realised from any random gradient field with law $\Pp_c$ by
sampling $\omega$ with this rule, and then has the law it has under $\mu_{\Z^2}$. The measure $\mu_{\Z^2}$ is
invariant under the global flip of both spins, since $\mu^+_{\mathcal V}$ and $\mu^-_{\mathcal V}$ are exchanged by it and have
the same limit; statements below about $(\nabla h,\omega)$ do not depend on the global sign.

\subsection{Circuits and the Markov property}\label{subsec:circuits}

An \emph{$\omega$-circuit} is a self-avoiding circuit of $E^\circ$ all of whose edges are open. The height
is constant on its faces, since $\sigma^\circ$ is constant along open edges and diagonally adjacent even
faces with equal $\sigma^\circ$ have equal heights. Fix the odd face $o:=(1,0)$. An $\omega$-circuit $\mathfrak C$
\emph{surrounds} $o$ if $o$ is a face of the even domain $\mathcal V_{\mathfrak C}$ that it bounds.

\begin{lemma}[Nested circuits]\label{lem:circuits}
$\mu_{\Z^2}$-almost surely, $o$ is surrounded by infinitely many $\omega$-circuits on which
$\sigma^\circ=+$ and infinitely many on which $\sigma^\circ=-$. Hence there is almost surely an infinite
nested family of $\omega$-circuits surrounding $o$ in which consecutive circuits have different heights.
The same holds with $o$ replaced by any finite box.
\end{lemma}

\begin{proof}
By \cite[Corollary~16.6]{DKLM}, for $r\ge4$, a point $x$, and an even domain $\mathcal V$ whose boundary surrounds
$\mathrm{Ball}_{2r}(x)$, the $\mu^+_{\mathcal V}$-probability that the annulus $\mathrm{Ball}_{2r}(x)\setminus\mathrm{Ball}_r(x)$
contains an $\omega$-circuit with $\sigma^\circ=-$ around $x$ is at least a constant $c_{\mathrm{circ}}>0$,
conditionally on any event measurable with respect to the even spins and the edges not meeting
$\mathrm{Ball}_{2r}(x)$; the same holds for $\sigma^\circ=+$. The balls are $\ell^\infty$-boxes. Applying this to
the annuli at scales $2^ir$ from the outside in, and passing to the limit with
\cite[Theorem~17.1]{DKLM}, gives infinitely many circuits of each sign almost surely. Two
$\omega$-circuits surrounding $o$ either share a face or are nested, because $E^\circ$ is planar; circuits
with different $\sigma^\circ$ share no face and carry different heights. For a box, the same annulus
argument applies around its centre.
\end{proof}

\emph{Outermost circuits.} Consider a property of $\omega$-circuits that is inherited by the circuit bounding
the outer face of $\mathcal V_{\mathfrak C}\cup \mathcal V_{\mathfrak C'}$; we use ``surrounds $o$ and lies in a given domain'', possibly
together with ``has height different from a given value'', which is inherited because circuits that
share a face have the same height. If two circuits with such a property surround $o$, the outer
boundary of $\mathcal V_{\mathfrak C}\cup \mathcal V_{\mathfrak C'}$ is again a self-avoiding $\omega$-circuit with the property: both domains
contain $o$, so the union has no pinch point. Hence among finitely many candidates there is a unique
outermost one, as in \cite[proofs of Theorem~16.4 and Lemma~17.3]{DKLM}.

\begin{lemma}[Strong Markov property]\label{lem:Markov}
Let $\mathcal C$ be a random self-avoiding circuit of $E^\circ$ such that, for every deterministic circuit
$\mathfrak C_0$, the event $\{\mathcal C=\mathfrak C_0\}$ is measurable with respect to the spins and edges on $\mathfrak C_0$ and
outside $\mathcal V_{\mathfrak C_0}$ and is contained in $\{\mathfrak C_0\subset\omega\}$. Then under $\mu_{\Z^2}$, conditionally on
$\{\mathcal C=\mathfrak C_0\}$ and on the configuration on $\mathfrak C_0$ and outside $\mathcal V_{\mathfrak C_0}$, the configuration inside $\mathcal V_{\mathfrak C_0}$
has law $\mu^\flat_{\mathcal V_{\mathfrak C_0}}$, where $\flat$ is the value of $\sigma^\circ$ on $\mathfrak C_0$. In terms of heights, the
field $h-h(\mathfrak C_0)$ inside $\mathcal V_{\mathfrak C_0}$ has the law of $h$ under $\mu^+_{\mathcal V_{\mathfrak C_0}}$, and the joint law of
$(h-h(\mathfrak C_0),\omega)$ inside is invariant under $h-h(\mathfrak C_0)\mapsto-(h-h(\mathfrak C_0))$ with $\omega$ unchanged.
\end{lemma}

\begin{proof}
For even domains $\mathcal V\subset B$, local $f$ of the configuration in $\mathcal V$ and local $g$ of the configuration
outside $\mathcal V$, \cite[Lemma~14.12]{DKLM} gives
$\mu^\#_B[f\cdot g\cdot\ind{\partial\mathcal V\subset\omega^\flat}]=\mu^\flat_{\mathcal V}[f]\cdot\mu^\#_B[g\cdot\ind{\partial\mathcal V\subset\omega^\flat}]$,
where $\omega^\flat$ denotes open edges with $\sigma^\circ=\flat$. Both sides are limits of local quantities, so
letting $B\uparrow\Z^2$ with \cite[(306)]{DKLM} gives the same identity for $\mu_{\Z^2}$, and a monotone class
argument extends it to bounded $g$ measurable with respect to the configuration outside $\mathcal V$. Summing
over the deterministic circuits $\mathfrak C_0$ gives the statement for $\mathcal C$, as in
\cite[(299) and (310)]{DKLM}. Since $\mu^+_{\mathcal V}$ and $\mu^-_{\mathcal V}$ are exchanged by the global flip and have the same
gradient law, the field $h-h(\mathfrak C_0)$ inside has the law of $h$ under $\mu^+_{\mathcal V_{\mathfrak C_0}}$, and (248) and
Lemma~\ref{lem:planeGibbs}(c) give the symmetry, with $\omega$ unchanged because the rule for $\omega$
depends on $h$ only through $A(h)$, which is invariant under $h\mapsto-h$.
\end{proof}

The circuits used below satisfy the hypothesis of Lemma~\ref{lem:Markov}: the outermost $\omega$-circuit
surrounding $o$ in a box is determined by the edges outside it, and the outermost $\omega$-circuit
surrounding $o$ strictly inside a given circuit with height different from that circuit is determined
by the spins and edges outside it together with the sign on it.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, font=\scriptsize,
  solidc/.style={line width=0.9pt},
  dashc/.style={line width=0.9pt, dash pattern=on 3pt off 1.5pt}]
\foreach \r/\ph/\st/\th/\ly/\lab in {2.6/0/solidc/38/1.75/{$\mathcal C_0$, height $a_0$},
                             1.95/40/solidc/22/0.95/{$\mathcal C_1$, height $a_1=a_0+\varepsilon_1m_1$},
                             1.35/95/solidc/5/0.15/{$\mathcal C_2$, height $a_2=a_1+\varepsilon_2m_2$},
                             0.8/160/solidc/-30/-0.65/{$\mathcal C_3$, height $a_3=a_2+\varepsilon_3m_3$}}{
  \draw[\st] plot[smooth cycle, samples=36, domain=0:350] ({\r*(1+0.11*sin(3*\x+\ph))*cos(\x)},{0.78*\r*(1+0.11*sin(3*\x+\ph))*sin(\x)});
  \pgfmathsetmacro{\px}{\r*(1+0.11*sin(3*\th+\ph))*cos(\th)}
  \pgfmathsetmacro{\py}{0.78*\r*(1+0.11*sin(3*\th+\ph))*sin(\th)}
  \draw[black!55, line width=0.4pt] (\px,\py) -- (3.45,\ly);
  \node[anchor=west] at (3.5,\ly) {\lab};
}
\fill (0,0) circle (1.4pt) node[below=1pt] {$o$};
\end{tikzpicture}
\caption{The circuit argument for roughness. Around a face $o$ the plane measure has infinitely many
nested open circuits, on each of which the height is constant; $\mathcal C_{i}$ is the outermost one
inside $\mathcal C_{i-1}$ whose height differs from that of $\mathcal C_{i-1}$. By the Markov property and
a reflection symmetry inside each circuit (Lemma~\ref{lem:Markov}), the signs $\varepsilon_i$ of the
height increments between consecutive circuits are independent fair coin flips given everything else.
If $\Pp_c$ were the gradient of a Gibbs measure $\nu$ on heights, the height at $o$ under $\nu$ would be the
height of an outer circuit plus a sum of more and more independent symmetric increments, which cannot
have a tight law (Proposition~\ref{prop:rough}). The same random
walk of circuit heights appears in \cite[Section~4]{GlazmanLammers}.}
\label{fig:circuits}
\end{figure}

\subsection{Tail triviality}\label{subsec:tail}

\begin{lemma}[Tail triviality]\label{lem:tail}
$\mu_{\Z^2}$ is trivial on the tail $\sigma$-field of $(\sigma^\circ,\omega,\sigma^\bullet)$. Hence $\Pp_c$ is
tail-trivial and ergodic under the translations of $\Z^2$.
\end{lemma}

\begin{proof}
Let $A$ be an event depending on the configuration in $\mathrm{Ball}_r$, $T$ a tail event, and $\varepsilon>0$.
By \cite[Theorem~17.1]{DKLM} there is $r'>r$ with $|\mu^\pm_{\mathcal V}(A)-\mu_{\Z^2}(A)|\le\varepsilon$ for every even domain
$\mathcal V$ whose boundary surrounds $\mathrm{Ball}_{r'}$. For $R>r'$ let $\mathcal G_R$ be the event that some
$\omega$-circuit in $\mathrm{Ball}_R$ surrounds $\mathrm{Ball}_{r'}$, and let $\mathcal C$ be the outermost one. The
event $T$ is measurable with respect to the configuration outside $\mathcal V_{\mathcal C}$, so by
Lemma~\ref{lem:Markov},
$|\mu_{\Z^2}(A\cap T\cap\mathcal G_R)-\mu_{\Z^2}(A)\,\mu_{\Z^2}(T\cap\mathcal G_R)|\le\varepsilon$. Letting $R\to\infty$
($\mu_{\Z^2}(\mathcal G_R)\to1$ by Lemma~\ref{lem:circuits}) and $\varepsilon\to0$ gives
$\mu_{\Z^2}(A\cap T)=\mu_{\Z^2}(A)\mu_{\Z^2}(T)$, so $\mu_{\Z^2}(T)\in\{0,1\}$. The gradient field is a function of
the spins. For ergodicity, let $I$ be a translation-invariant event and $A$ a local event with
$\Pp_c(I\,\triangle\,A)<\varepsilon$. By tail triviality and reverse martingale convergence,
$\sup_{B}|\Pp_c(A\cap B)-\Pp_c(A)\Pp_c(B)|\to0$ over events $B$ measurable outside $\Lambda_N$ as $N\to\infty$, so
$\Pp_c(A\cap\theta_xA)\to\Pp_c(A)^2$ as $|x|\to\infty$, while $|\Pp_c(A\cap\theta_xA)-\Pp_c(I)|\le2\varepsilon$. Hence
$\Pp_c(I)=\Pp_c(I)^2$.
\end{proof}

Ergodicity and extremality of the full-plane spin measure are also proved in
\cite[Proposition~4.11]{GlazmanLammers}, for $0<a,b\le c\le a+b$; for $c\in[\sqrt3,2]$, Lis proves that the
torus measures converge to an ergodic, polynomially mixing limit \cite[Theorem~1.1]{Lis}. We
included the argument above because it uses only the Markov property of Lemma~\ref{lem:Markov}, which
is needed again below.

\subsection{Roughness}\label{subsec:rough}

\begin{proposition}[Roughness]\label{prop:rough}
There is no Gibbs measure $\nu$ on heights, translation-invariant or not, whose gradient law is $\Pp_c$.
\end{proposition}

\begin{proof}
Suppose that $\nu$ exists, and let $h$ denote the honest height under $\nu$. Sample $\omega$ given $\nabla h$
as in Lemma~\ref{lem:planeGibbs}(c), and let $Q$ be the joint law of $(h,\omega)$; then $(\nabla h,\omega)$ has
its law under $\mu_{\Z^2}$.

\emph{Step 1: the honest exterior does not bias the interior.} Let $\mathcal C$ be a circuit as in
Lemma~\ref{lem:Markov}, and $\mathcal H_{\mathcal C}$ the $\sigma$-field generated by $\mathcal C$, by $\omega$ on $\mathcal C$ and
outside $\mathcal V_{\mathcal C}$, and by the honest heights of the faces not strictly inside $\mathcal C$. We claim that,
conditionally on $\mathcal H_{\mathcal C}$, the pair $(h-h(\mathcal C),\omega)$ inside $\mathcal V_{\mathcal C}$ has the law given
by Lemma~\ref{lem:Markov}. Let $\Lambda$ be a box containing the region where $\mathcal C$ lies (for the circuits
used below, a fixed box) and $b$ a face outside $\Lambda$. By the Gibbs property of $\nu$ and the
covariance of $\gamma_\Lambda$ under constant shifts, conditionally on the honest heights outside $\Lambda$ the
gradient field on $\Lambda$ and across its boundary has a law that depends only on the gradient field
outside $\Lambda$. Since the complement of $\Lambda$ is connected, $h(b)$ is therefore conditionally
independent of $(\nabla h,\omega)$ given the gradient field outside $\Lambda$; this uses neither translation
invariance nor any other property of $\nu$. The $\sigma$-field $\mathcal H_{\mathcal C}$ is generated by gradient
information on $\mathcal C$ and outside it together with $h(b)$, so the conditional law of the interior given
$\mathcal H_{\mathcal C}$ equals its conditional law given the gradient information alone, which is the one in
Lemma~\ref{lem:Markov}.

\emph{Step 2: a random walk of circuit heights.} This is the mechanism of \cite[Section~4]{GlazmanLammers}.
Fix $R$. Let $\mathcal C_0$ be the outermost $\omega$-circuit
surrounding $o$ in $\mathrm{Ball}_R$, and $a_0:=h(\mathcal C_0)$. Recursively, as long as one exists, let
$\mathcal C_i$ be the outermost $\omega$-circuit surrounding $o$ strictly inside $\mathcal C_{i-1}$ with
$h(\mathcal C_i)\ne h(\mathcal C_{i-1})$. Let $T=T_R$ be the number of steps, with $T_R:=0$ if $\mathcal C_0$ does not
exist; $a_i:=h(\mathcal C_i)$, $m_i:=|a_i-a_{i-1}|\ge2$, $\varepsilon_i:=\operatorname{sign}(a_i-a_{i-1})$, and
$Y:=h(o)-a_T$. For $1\le i\le T$ let $\Xi_i$ be the map that reflects $h$ inside $\mathcal C_{i-1}$ about
$a_{i-1}$ and then reflects the new $h$ inside $\mathcal C_i$ about its new height, with $\omega$ unchanged.
Each of the two reflections preserves $Q$, by Step~1 and the symmetry in Lemma~\ref{lem:Markov}. Both
preserve $T$ and the circuits $\mathcal C_0,\dots,\mathcal C_T$ as sets: a circuit that crosses
$\mathcal C_{i-1}$ shares a face with it and so has height $a_{i-1}$, which the first reflection fixes, and
the defining properties of the circuits are invariant under reflection of the interior. The composition
changes $\varepsilon_i$ to $-\varepsilon_i$ and leaves $a_0$, all $m_j$, all $\varepsilon_j$ with $j\ne i$, and $Y$
unchanged; inside $\mathcal C_i$ it is the shift $h\mapsto h-2\varepsilon_im_i$. Therefore, conditionally on
$\mathcal G:=\sigma(a_0,T,(\mathcal C_i),(m_i),Y)$, the signs $\varepsilon_1,\dots,\varepsilon_T$ are independent and
uniform. Since $h(o)=a_0+\sum_{i\le T}\varepsilon_im_i+Y$, Lemma~\ref{lem:LO} gives, for every integer $j$,
\[
\nu(h(o)=j)\le \E_Q[\beta(T_R)],\qquad \beta(T):=\binom{T}{\lfloor T/2\rfloor}2^{-T}.
\]

\emph{Step 3.} By Lemma~\ref{lem:circuits} there is almost surely an infinite nested family of
$\omega$-circuits around $o$ in which consecutive circuits have different heights. If $\mathrm{Ball}_R$
contains $2m$ such circuits, then by induction $\mathcal C_i$ exists for $i\le m$ and its domain contains
that of the $2i$-th of them, so $T_R\ge m$. Hence $T_R\to\infty$ almost surely as $R\to\infty$,
$\E_Q[\beta(T_R)]\to0$, and $\nu(h(o)=j)=0$ for every $j$, which is absurd.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
Lemma~\ref{lem:planeGibbs}, Lemma~\ref{lem:tail} and Proposition~\ref{prop:rough}.
\end{proof}

The hypotheses $1\le c\le2$ enter through the results of \cite{DKLM} used here: Theorem~2.2,
Corollary~16.6, Theorem~17.1 and Lemma~18.7, all of which rest on \cite[Theorem~16.4]{DKLM}; and through
the coupling of Lemma~\ref{lem:planeGibbs}(c), which needs $c\ge1$.

\section{Proofs of Theorem~\ref*{thm:main} and Corollaries~\ref*{cor:minimiser} and~\ref*{cor:ID}}\label{sec:proofs}

Theorem~\ref{thm:main} is now a combination of Theorems~\ref{thm:smooth} and~\ref{thm:plane}. The variational
characterisation adds the ergodic decomposition and the strict convexity of the surface tension, and the
identification is the argument of \cite[Section~4]{OAI225} with the characterisation in place of the remark
it cites. Corollary~\ref{cor:domains} is proved in Section~\ref{sec:domains}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $1<c\le2$ and let $\mu$ be a translation-ergodic gradient Gibbs measure of slope $0$. By
Theorem~\ref{thm:plane}, $\Pp_c$ is also one. By Lemma~\ref{lem:SFE}(iii) both are equilibrium states. If
$\mu\ne\Pp_c$, Theorem~\ref{thm:smooth} shows that $\Pp_c$ is smooth, which contradicts
Theorem~\ref{thm:plane}.
\end{proof}

\begin{remark}[The case $c=1$]\label{rem:c1}
At $c=1$ the model is a Lipschitz simply attractive potential (Proposition~\ref{prop:notNN}), so
\cite[Theorem~9.1.1]{Sheffield} gives at most one \emph{minimal gradient phase} of slope $0$, an interior
slope ($(\frac12,\frac12)$ in the coordinates $\psi$, inside $U_\Phi=(0,1)^2$), for the
translation group, that is, one ergodic gradient measure of slope $0$ that minimises the specific free
energy among measures of its slope. By \cite[Theorem~6.3.1]{Sheffield} every ergodic gradient Gibbs measure of slope $0$ is
such a phase, and $\Pp_1$ is an ergodic gradient Gibbs measure of slope $0$ by Theorem~\ref{thm:plane}. So the conclusion of
Theorem~\ref{thm:main} holds at $c=1$ as well.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:minimiser}]
By Theorem~\ref{thm:plane} and Lemma~\ref{lem:SFE}, $\Pp_c$ minimises the specific free energy. Let $\mu$ be a
translation-invariant measure that does. The specific free energy is affine on translation-invariant
measures and respects the ergodic decomposition \cite[Lemma~3.3.1 and Theorem~3.3.2]{Sheffield}, so
almost every ergodic component $\mu'$ of $\mu$ minimises it, that is $\SFE(\mu')=\sigma_c(0)$. By definition
of the surface tension, $\SFE(\mu')\ge\sigma_c(S(\mu'))$, where $S(\mu')$ is the slope.

The slopes of finite surface tension form the square $[-1,1]^2$ in height coordinates: random
height functions $h(x)=f_1(x_1)+f_2(x_2)$, with $f_i$ having independent unit steps of mean $u_i$,
realise every slope $u\in[-1,1]^2$ by translation-invariant measures, and every function on the faces with
unit steps between NN-adjacent faces is the height function of an arrow configuration. So $0$ is an
interior point. For $c\ge1$ the surface tension is strictly convex on the interior of the set of slopes
\cite[Theorem~13.16]{LammersTassy}; the condition there, $c_+c_-\ge\max\{a_+a_-,b_+b_-\}$ in their
notation, reads $c\ge1$ when $a=b=1$, and their surface tension agrees with $\sigma_c$ up to an additive
constant and the change of coordinates of Section~\ref{sec:gradient}, both being defined from the
energy $-\log w$ per vertex. The function $\sigma_c$ is even (Lemma~\ref{lem:SFE}). If it were minimal at
some $u\ne0$, it would be constant on the segment from $-u$ to $u$, contradicting strict convexity near
the interior point $0$. So $\sigma_c(u)>\sigma_c(0)$ for $u\ne0$, and $S(\mu')=0$.

A translation-invariant measure of finite slope that minimises the specific free energy among measures
of its slope is a gradient Gibbs measure \cite[Theorem~2.5.2]{Sheffield}, which applies by
Proposition~\ref{prop:LSAP}. So almost every ergodic component of $\mu$ is a translation-ergodic gradient
Gibbs measure of slope $0$, hence equal to $\Pp_c$ by Theorem~\ref{thm:main}. Therefore $\mu=\Pp_c$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ID}]
The sector event is invariant under the translations of the torus, so each $\Pp^{(n_L)}_{N,L}$ is, and so is
the local limit $\rho_c$, which exists by (O1). The functional minimised in (O2),
$\mu\mapsto-\mathsf h(\mu)-\E_\mu\log w_0$ over translation-invariant measures, is $-P(\mu)$, which differs
from $\SFE$ by a constant (Lemma~\ref{lem:SFE}). So $\rho_c$ is a translation-invariant minimiser of the
specific free energy, and $\rho_c=\Pp_c$ by Corollary~\ref{cor:minimiser}.
\end{proof}

We have used (O1) and (O2) as stated in \cite{OAI225} and have not checked their proofs. The Gibbs property of $\rho_c$, which is not needed here,
also follows directly: for a box $B$ and $N$ large, the sector event is determined by any column that
does not meet $B$, so conditionally on the configuration outside $B$ the measure $\Pp^{(n)}_{N,L}$ restricted
to $B$ is the six-vertex specification, and the property passes to the local limit.

\section{The limit in domains}\label{sec:domains}

This section proves Corollary~\ref{cor:domains}. Subsection~\ref{subsec:same} checks that \cite{OAI225},
\cite{DKLM} and \cite{ADHLM} define the same full-plane measure and observables. Subsection~\ref{subsec:member}
shows that the full-plane statement of \cite{OAI225} gives membership in $\ICI$, whatever convention is used
for points on grid lines. Subsection~\ref{subsec:harm} writes out a harmonicity statement at positive mesh
used in the proof of \cite[Theorem~1.3]{ADHLM}.

Throughout this section $c\in[1,2]$ and $\Delta=1-c^2/2$. For a mesh $\delta>0$ and a point $u\in\R^2$
off the grid lines of $\delta\Z^2$, $h_\delta(u)$ is the height of the face of $\delta\Z^2$ containing $u$, a
face being identified with its lower left corner. A \emph{grid-line rule} assigns to each $\delta$ and each
point $p$ on a grid line a face of $\delta\Z^2$ whose closure contains $p$, without reference to the
configuration, and $h_\delta(p)$ is the height of that face. The \emph{floor rule} takes the face with lower
left corner $(\delta\lfloor p_1/\delta\rfloor,\delta\lfloor p_2/\delta\rfloor)$; it is the convention of
\cite[(7)]{DKLM} and \cite[Section~1.1]{OAI225}.

Let $G(x,y):=-\frac1{2\pi}\log|x-y|$, let $\Gamma$ be the full-plane Gaussian free field with covariance
kernel $G$, and for points $u_1,u_1',u_2,u_2'$ put
\begin{equation}\label{eq:K}
\mathcal K(u_1,u_1';u_2,u_2'):=G(u_1',u_2')-G(u_1',u_2)-G(u_1,u_2')+G(u_1,u_2),
\end{equation}
the covariance of the increments $\Gamma(u_1')-\Gamma(u_1)$ and $\Gamma(u_2')-\Gamma(u_2)$.

\begin{definition}[The set $\ICI$]\label{def:ICI}
Fix a grid-line rule. Following \cite[(11)]{ADHLM}, $\ICI$ is the set of $\Delta\in[-1,\frac12]$ such that,
for every $k\ge1$ and all distinct points $u_1,u_1',\dots,u_k,u_k'\in\R^2$,
\begin{equation}\label{eq:ICI}
\E_{\Pp_c}\Bigl[\prod_{i=1}^k\bigl(h_\delta(u_i)-h_\delta(u_i')\bigr)\Bigr]\ \xrightarrow[\delta\to0]{}\
v^{k/2}\,\E\Bigl[\prod_{i=1}^k\bigl(\Gamma(u_i)-\Gamma(u_i')\bigr)\Bigr],\qquad v=\frac{2}{\arccos\Delta}.
\end{equation}
\end{definition}

In \cite[footnote~2]{ADHLM} the ambiguity on grid lines is left open, with the observation that any
deterministic rule fixed in advance resolves it and that it has no effect on their results. The results below hold for every grid-line rule.

\begin{definition}[The full-plane statement at $c$]\label{def:O1}
Following \cite[Theorem~1.1(3)]{OAI225}, the \emph{full-plane statement holds at $c$} if, for every
$k\ge1$ and with $h_\delta$ defined by the floor rule,
\begin{equation}\label{eq:O1}
\E_{\Pp_c}\Bigl[\prod_{i=1}^k\bigl(h_\delta(u_i')-h_\delta(u_i)\bigr)\Bigr]\ \xrightarrow[\delta\to0]{}\
v(c)^{k/2}\sum_{\mathfrak p}\prod_{\{i,j\}\in\mathfrak p}\mathcal K(u_i,u_i';u_j,u_j'),\qquad v(c)=\frac1{\arcsin(c/2)},
\end{equation}
uniformly on compact sets of tuples $(u_i,u_i')_{i\le k}$ with $\{u_i,u_i'\}\cap\{u_j,u_j'\}=\emptyset$ for
$i\ne j$, where the sum is over the pairings $\mathfrak p$ of $\{1,\dots,k\}$ and is zero for odd $k$.
\end{definition}

Since $\arccos(1-c^2/2)=2\arcsin(c/2)$, the two variances agree, $v(c)=2/\arccos\Delta$, and we write $v$
for both. The differences in \eqref{eq:ICI} and \eqref{eq:O1} are taken in opposite orders, each as in
its source.

\subsection{The two works concern the same measure}\label{subsec:same}

\begin{proposition}\label{prop:same}
The plane law of \cite[Section~1.1]{OAI225} is the measure $\Pp_c$ of Definition~\ref{def:plane}, and the
height functions and their rescalings in \cite{OAI225}, \cite{DKLM} and \cite{ADHLM} agree off the grid
lines. In particular \eqref{eq:O1} and \eqref{eq:ICI} concern the same expectations, up to the
grid-line rule.
\end{proposition}

\begin{proof}
\emph{Weights.} In \cite{DKLM} the vertex types $1$--$2$, $3$--$4$ and $5$--$6$ have weights $a$, $b$ and
$c$, and types $5$ and $6$ are the two vertices whose horizontal arrows both point in or both point
out. In \cite{OAI225} those two vertices have weight $c$ and the other four weight $1$. With $a=b=1$ the
finite-volume measures on a torus coincide.
\emph{Conditioning and limits.} Both condition on the balanced sector with $L$ even, and both let
$N\to\infty$ first and then $L\to\infty$ in the local weak topology; the limit exists by
\cite[Theorem~2.2]{DKLM}.
\emph{Heights.} In all three works the face to the left of an arrow is one unit higher, a point off the
grid lines takes the value of the face containing it, and $h_\delta(u)=h(u/\delta)$. The kernel $G$ is the
same.
\emph{The measure in \cite[(11)]{ADHLM}.} The condition there is formulated for ``the unique
flip-symmetric Gibbs measure'', with a reference to \cite{DKLM} for its definition. The measure defined in
\cite{DKLM} is the limit of Definition~\ref{def:plane}, and the proofs of \cite{ADHLM} use that limit:
their full-plane measure is the one of \cite[Sections~14--17]{DKLM}, whose gradient marginal is $\Pp_c$ by
\cite[Lemma~18.7]{DKLM}, and it is reached from balanced cylinders in \cite[Theorem~6.3]{ADHLM}. For
Read as in the remark after \cite[(6)]{DKLM}, as the unique flip-symmetric gradient Gibbs measure that is
ergodic under translations, the phrase designates $\Pp_c$ for $1\le c\le2$ (Theorem~\ref{thm:main} and
Remark~\ref{rem:c1}); without ergodicity it designates no single measure, since a phase of nonzero slope
averaged with its flip is flip-symmetric; and no Gibbs measure on heights has gradient law $\Pp_c$
(Theorem~\ref{thm:plane}).
\end{proof}

\begin{remark}[The construction of \cite{OAI225} for $1\le c<\sqrt2$]\label{rem:lower}
For $c<\sqrt2$ the construction of \cite{OAI225} uses the balanced sector, so the state it studies is the
limit of Definition~\ref{def:plane}. Sections~4 and~8 of \cite{OAI225} describe the change of regime at $c=1$
and its Section~3 at $c=\sqrt2$; for $1\le c<\sqrt2$ the direct argument given there for $c<1$ applies, with
one exception. At $c=1$ a step that compares the states obtained with the roles of the two axes exchanged
uses a matrix that is singular there. At $c=1$ the comparison follows instead from the invariance of
$\Pp_c$ under the automorphisms of $\Z^2$ \cite[Theorem~2.2]{DKLM}, on the assumption, which we have not
verified, that the state obtained in \cite{OAI225} with the axes exchanged is the limit of
Definition~\ref{def:plane} with the axes exchanged.
\end{remark}

\subsection{Membership}\label{subsec:member}

\begin{proposition}[Independence of the grid-line rule]\label{prop:rule}
If the full-plane statement holds at $c$, then \eqref{eq:ICI} holds for all distinct points and every
grid-line rule; in particular $\Delta\in\ICI$.
\end{proposition}

\begin{proof}
Let $u_1,u_1',\dots,u_k,u_k'$ be distinct; they satisfy the disjointness condition of
Definition~\ref{def:O1}. By Wick's formula,
$\E[\prod_{i=1}^kv^{1/2}(\Gamma(u_i')-\Gamma(u_i))]=v^{k/2}\sum_{\mathfrak p}\prod_{\{i,j\}\in\mathfrak p}\mathcal K(u_i,u_i';u_j,u_j')$,
the right side of \eqref{eq:O1}. The products in \eqref{eq:ICI} and \eqref{eq:O1} differ by the factor
$(-1)^k$, which is $1$ for even $k$, and for odd $k$ both limits vanish. Hence \eqref{eq:ICI} holds
under the floor rule.

For another rule and a point $p$, let $\zeta_\delta(p)$ be the centre of the face whose height defines
$h_\delta(p)$. Then $h_\delta(p)$ is the floor-rule value at $\zeta_\delta(p)$, which lies off the grid lines,
and $|\zeta_\delta(p)-p|\le\delta/\sqrt2$. Let $d_0>0$ be the smallest distance between two of the points
and $\mathcal Q$ the set of tuples within distance $d_0/4$ of $(u_i,u_i')_{i\le k}$ in each coordinate. It
is compact and consists of tuples of distinct points, so the convergence in \eqref{eq:O1} is uniform on
$\mathcal Q$ and the limit is continuous there. For $\delta<d_0/4$ the tuple of centres lies in $\mathcal Q$ and
tends to $(u_i,u_i')_{i\le k}$, so the expectation in \eqref{eq:ICI}, the floor-rule expectation at the
tuple of centres, converges to the value of the limit at $(u_i,u_i')_{i\le k}$.
\end{proof}

A rule whose choice of face depends on the configuration, such as taking the largest adjacent value, is
not covered: it changes $h_\delta(p)$ by a bounded local random variable whose correlation with a distant
increment is not controlled by \eqref{eq:O1}.

\subsection{Discrete harmonicity}\label{subsec:harm}

The proof of \cite[Theorem~1.3]{ADHLM} uses, besides membership in $\ICI$ and inputs available for every
$c\in[1,2]$, one statement about the full-plane measure at positive mesh: the correlation between a
circle-average defect of the height function and that of its reflection in a line vanishes as
$\delta\to0$ \cite[(113)]{ADHLM}. The reference given there is a proposition of \cite{DKLM} on the
harmonicity of the limiting correlation functions \cite[Proposition~7.2]{DKLM}. The analogous step for $-1\le\Delta\le-\frac12$ is stated in one sentence in
\cite[after (143)]{DKLM}, by uniform convergence and harmonicity of the limiting covariance. We write the
argument out at positive mesh, uniformly over the lines involved, from membership in $\ICI$ alone.

\begin{lemma}[Discrete harmonicity]\label{lem:harm}
Let $\Delta\in\ICI$ for some grid-line rule, and let $h_\delta$ be defined with any grid-line rule. Fix
$r>0$, $\eta>0$, $C_0\ge0$ and a compact set $\mathcal L$ of pairs $(x,\ell)$ with $x\in\R^2$ and $\ell$ a line
at distance at least $r+\eta$ from $x$; write $p\mapsto p^\dagger$ for the reflection in $\ell$. For each
$\delta$ and each $(x,\ell)$ let $f\mapsto f^\dagger$ be a map on the faces of $\delta\Z^2$ such that the centre
of $f^\dagger$ is within $C_0\delta$ of the reflection of the centre of $f$, and put $h^\dagger(f):=h(f^\dagger)$.
With $\mathcal D_rF(x):=F(x)-\avint_{\partial B_r(x)}F(s)\,\dd s$,
\begin{equation}\label{eq:harm}
\sup_{(x,\ell)\in\mathcal L}\Bigl|\E_{\Pp_c}\bigl[\mathcal D_rh_\delta(x)\cdot\mathcal D_rh^\dagger_\delta(x)\bigr]\Bigr|
\ \xrightarrow[\delta\to0]{}\ 0,
\end{equation}
the supremum being also over all such face maps.
\end{lemma}

\begin{proof}
Let $\mathcal F^{(\delta)}_2(u_1,u_1';u_2,u_2'):=\E_{\Pp_c}[(h_\delta(u_1')-h_\delta(u_1))(h_\delta(u_2')-h_\delta(u_2))]$ with
$h_\delta$ defined by the floor rule, and let $D_2$ be the set of tuples with
$\{u_1,u_1'\}\cap\{u_2,u_2'\}=\emptyset$.

\emph{Step 1: uniform convergence.} We claim that $\mathcal F^{(\delta)}_2\to v\,\mathcal K$ uniformly on compact
subsets of $D_2$. If the convergence failed on some compact set along $\delta_n\to0$, choose a countable
dense set of tuples of distinct points with no coordinate in $\bigcup_n\delta_n\Z$. At these tuples no
grid-line rule is involved, so \eqref{eq:ICI} with $k=2$ gives pointwise convergence along $\delta_n$, and
\cite[Corollary~4.6]{DKLM}, valid for $c\in[1,2]$, upgrades pointwise convergence on a countable dense
set to uniform convergence on compact sets, a contradiction.

\emph{Step 2: face centres.} For a point $p$ let $\zeta(p)$ be the centre of the face that defines
$h_\delta(p)$ under the rule of the lemma, and $\zeta^\dagger(p)$ the centre of the image of that face under
$f\mapsto f^\dagger$. Then $h_\delta(p)$ and $h^\dagger_\delta(p)$ are the floor-rule values at $\zeta(p)$ and
$\zeta^\dagger(p)$, with $|\zeta(p)-p|\le\delta/\sqrt2$ and $|\zeta^\dagger(p)-p^\dagger|\le(C_0+1)\delta$, the second
because the reflection is an isometry.

\emph{Step 3: an integral formula.} $\mathcal D_rh_\delta(x)$ is the average over $s\in\partial B_r(x)$ of
$h_\delta(x)-h_\delta(s)$, and similarly for $h^\dagger_\delta$. All integrands are bounded for fixed $\delta$,
so by Fubini's theorem
\[
\E_{\Pp_c}\bigl[\mathcal D_rh_\delta(x)\,\mathcal D_rh^\dagger_\delta(x)\bigr]
=\avint_{\partial B_r(x)}\avint_{\partial B_r(x)}\mathcal F^{(\delta)}_2\bigl(\zeta(s),\zeta(x);\zeta^\dagger(t),\zeta^\dagger(x)\bigr)\,\dd s\,\dd t ,
\]
in which every argument of $\mathcal F^{(\delta)}_2$ is a face centre.

\emph{Step 4: passage to the limit.} Let $\mathcal Q$ be the set of tuples $(s,x;t^\dagger,x^\dagger)$ with
$(x,\ell)\in\mathcal L$ and $s,t\in\partial B_r(x)$; it is compact. The discs $\bar B_r(x)$ and $\bar B_r(x^\dagger)$
lie on opposite sides of $\ell$ at distance at least $\eta$ from it, so every point of the first pair is at
distance at least $2\eta$ from every point of the second. Let $\mathcal Q'$ be the closed
$\eta/2$-neighbourhood of $\mathcal Q$, a compact subset of $D_2$ on which $\mathcal K$ is uniformly continuous. For
$(C_0+1)\delta\le\eta/2$ the argument of $\mathcal F^{(\delta)}_2$ above lies in $\mathcal Q'$ within $(C_0+1)\delta$ of
$(s,x;t^\dagger,x^\dagger)$, so Step~1 gives
\[
\sup_{(x,\ell)\in\mathcal L}\Bigl|\E_{\Pp_c}\bigl[\mathcal D_rh_\delta(x)\,\mathcal D_rh^\dagger_\delta(x)\bigr]
-v\avint_{\partial B_r(x)}\avint_{\partial B_r(x)}\mathcal K(s,x;t^\dagger,x^\dagger)\,\dd s\,\dd t\Bigr|\longrightarrow0 .
\]

\emph{Step 5: the limit vanishes.}
$\mathcal K(s,x;t^\dagger,x^\dagger)=G(x,x^\dagger)-G(x,t^\dagger)-G(s,x^\dagger)+G(s,t^\dagger)$. For
$y\in\{x^\dagger,t^\dagger\}$ the function $G(\cdot,y)$ is harmonic near $\bar B_r(x)$, so its average over
$\partial B_r(x)$ is $G(x,y)$, and the average of $\mathcal K$ over $s$ vanishes for every $t$.
\end{proof}

\begin{remark}[Use in \cite{ADHLM}]\label{rem:use}
In the proof of \cite[Proposition~7.1]{ADHLM} the statement is needed at the origin, for reflections in
horizontal lines that separate the support of the circle average from a family of rectangles, at a
distance from the origin bounded below by $r$ plus a positive margin and bounded above in terms of the
data of the proposition. The reflection of faces in \cite{ADHLM} is defined through face centres; it maps
faces to faces, so that $C_0=0$, when the line is a lattice translate of the lines of
\cite[(107)]{ADHLM}, and in general any choice of a face whose closure contains the reflected centre has
$C_0\le1$. Lemma~\ref{lem:harm} gives the required bound uniformly over such lines. It is a statement at
fixed $\Delta$, which is why $\delta_0$ may depend on $\Delta$ in Corollary~\ref{cor:domains}.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:domains}]
Proposition~\ref{prop:rule} gives $\Delta\in\ICI$ for every grid-line rule, and the theorems of
\cite{ADHLM} are stated for every $\Delta\in\ICI$; Remark~\ref{rem:use} explains the role of
Lemma~\ref{lem:harm} in their proof. Apart from this step, the inputs of \cite{ADHLM} for $\Delta\in\ICI$
that we have traced are stated in their sources for all $c\in[1,2]$ or all $c\ge1$; we have not traced
the proofs of \cite[Proposition~3.5 and Corollary~3.6]{ADHLM} and of the diagonal case of
\cite[Theorem~6.3]{ADHLM}.
\end{proof}

\appendix
\section{Two tools}\label{app:tools}

\subsection{The Lanford--Ruelle theorem for subshifts of finite type}

Let $\mathcal A$ be a finite alphabet and $\mathcal X\subset\mathcal A^{\Z^2}$ a subshift of finite type. An interaction
$\Phi=(\Phi_A)_{A\subset\Z^2\text{ finite}}$ assigns to each finite $A$ a function of the configuration on $A$;
it is translation-invariant and absolutely summable if $\Phi_{A+x}=\Phi_A\circ\theta_x$ and
$\sum_{A\ni0}\|\Phi_A\|_\infty<\infty$. Put $f_\Phi:=\sum_{A\ni0}\Phi_A/|A|$. A translation-invariant
probability measure $\mu$ on $\mathcal X$ is an \emph{equilibrium measure} for $f_\Phi$ if it maximises
$\mathsf h(\mu)-\mu(f_\Phi)$ over translation-invariant probability measures on $\mathcal X$ (for the six-vertex
potential on $\mathbb X$ this is an equilibrium state in the sense of Section~\ref{subsec:FE}); it is a \emph{Gibbs
measure} for $\Phi$ if, for every finite $A$, the conditional law of the configuration on $A$ given the
configuration $y$ off $A$ is proportional to $\exp(-\sum_{B\cap A\ne\emptyset}\Phi_B(u\vee y))$ on the
patterns $u$ with $u\vee y\in\mathcal X$ \cite[(7)]{BGMT}.

\begin{theorem}[{\cite[Theorem~1.1(b)]{BGMT}}]\label{thm:BGMT}
Let $\mathcal X$ be a subshift of finite type over a finite alphabet on $\Z^2$ and $\Phi$ a translation-invariant
absolutely summable interaction. Then every equilibrium measure for $f_\Phi$ is a Gibbs measure for $\Phi$.
\end{theorem}

The theorem is proved in \cite{BGMT} for subshifts with the topological Markov property on countable
amenable groups, and every subshift of finite type has that property \cite[p.~11]{BGMT}. It is used in
Lemma~\ref{lem:LR} for the nearest-neighbour subshift $\mathbb Y_N$ and a bounded interaction of finite
range.

\subsection{Anti-concentration}

\begin{lemma}[Erd\H{o}s~\cite{Erdos}]\label{lem:LO}
Let $m_1,\dots,m_T$ be nonzero integers and $\varepsilon_1,\dots,\varepsilon_T$ independent uniform signs. Then
$\sup_x\Pp(\sum_i\varepsilon_im_i=x)\le\binom{T}{\lfloor T/2\rfloor}2^{-T}$, which tends to $0$ as $T\to\infty$.
\end{lemma}

\begin{proof}
Replacing $\varepsilon_i$ by $-\varepsilon_i$ we may assume $m_i>0$. For fixed $x$, the sets $\{i:\varepsilon_i=+1\}$ of the
solutions form an antichain, since enlarging the set strictly increases the sum, so there are at most
$\binom{T}{\lfloor T/2\rfloor}$ of them by Sperner's theorem.
\end{proof}

\end{document}